\documentclass[11pt,letterpaper]{article}

\usepackage[margin=0.95in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{graphicx}
\graphicspath{{figures/}}
\usepackage{booktabs}
\usepackage{enumitem}
\usepackage{xurl}
\usepackage{hyperref}
\usepackage{microtype}
\usepackage{xcolor}
\usepackage{eso-pic}
\definecolor{slatenavy}{HTML}{4A607A}
\AddToShipoutPictureBG{\AtPageLowerLeft{\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{11mm}){\color{slatenavy}\rule{1.3mm}{1.3mm}}\put(\LenToUnit{\dimexpr\paperwidth-13.3mm\relax},\LenToUnit{\dimexpr\paperheight-12.3mm\relax}){\color{slatenavy}\rule{1.3mm}{1.3mm}}}}
\usepackage{caption}
\usepackage{subcaption}
\usepackage{array}
\usepackage{multirow}
\usepackage[numbers,sort&compress]{natbib}

\hypersetup{
  colorlinks=true,
  linkcolor=black,
  citecolor=black,
  urlcolor=blue,
  pdftitle={DNA Language Models Invert Human Splicing Wiring via Protein-Coding Grammar},
  pdfauthor={Dave Goel}
}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{hypothesis}[theorem]{Hypothesis}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Jint}{J_{\mathrm{intron}}}
\newcommand{\Jex}{J_{\mathrm{exon}}}
\newcommand{\Jdec}{J_{\mathrm{decoy}}}
\newcommand{\Rint}{R_{\mathrm{intron}}}
\newcommand{\Rex}{R_{\mathrm{exon}}}

\dimen\footins=9.2in
\title{\vspace{-2.0cm}\textbf{DNA Language Models Invert Human Splicing Wiring via Protein-Coding Grammar}}

\author{Dave Goel}
\date{}

\begin{document}
\maketitle
\thispagestyle{empty}

\begin{center}
\vspace{-1.5\baselineskip}
\footnotesize $\vphantom{1}$\href{https://doi.org/10.5281/zenodo.25364039}{December 17, 2026}\footnotemark[1] \textperiodcentered{} \href{https://mathpreprints.org/CJCSN.EPEXH}{mathpreprints.org/CJCSN.EPEXH}
\end{center}
{\renewcommand{\footnotesize}{\fontsize{7.0}{8.0}\selectfont}\footnotetext[1]{Public chronology (UTC; \href{https://mathpreprints.org/CJCSN.EPEXH}{mathpreprints.org/CJCSN.EPEXH} and \href{https://github.com/david44hello/paper_intron-bracket-paradox/tree/main/timestamps}{timestamp proofs}):
\begin{itemize}[leftmargin=1.05em,topsep=0.5pt,itemsep=0.2pt,parsep=0pt]\raggedright
\item \textbf{2026-12-18, 01:04 UTC} --- v1: \href{https://doi.org/10.5281/zenodo.25364039}{doi:10.5281/zenodo.25364039} (latest \href{https://doi.org/10.5281/zenodo.25364038}{25364038}) \textperiodcentered{} \href{https://github.com/david44hello/paper_intron-bracket-paradox/tree/v1}{GitHub v1}
\item \textbf{2026-12-20, 15:35 UTC} --- v2: \href{https://doi.org/10.5281/zenodo.25454527}{doi:10.5281/zenodo.25454527} \textperiodcentered{} \href{https://github.com/david44hello/paper_intron-bracket-paradox/tree/v2}{GitHub v2} \textperiodcentered{} \href{https://hexagonmath.org/2612.05139}{Hexagon 2612.05139}
\item \textbf{2026-12-22, 15:43 UTC} --- v3: \href{https://doi.org/10.5281/zenodo.25532100}{doi:10.5281/zenodo.25532100} \textperiodcentered{} \href{https://github.com/david44hello/paper_intron-bracket-paradox/tree/v3}{GitHub v3} \textperiodcentered{} \href{https://mathpreprints.org/CJCSN.EPEXH/mv3/}{mv3}
\item \textbf{2026-12-23, 02:49 UTC} --- v4: \href{https://doi.org/10.5281/zenodo.25549544}{doi:10.5281/zenodo.25549544} \textperiodcentered{} \href{https://github.com/david44hello/paper_intron-bracket-paradox/tree/v4}{GitHub v4}
\end{itemize}}}
\vspace{-0.2\baselineskip}

\begin{abstract}
\noindent Unsupervised multi-species DNA language models trained solely by evolutionary sequence likelihood predict splice-site mutations accurately, yet whether they learn vertebrate exon-definition coupling or an inverted coding-context statistical grammar remains open. We evaluate paired within-family splice-site perturbation couplings ($\Jint$ across introns versus $\Jex$ across exons) and in-silico spacer titrations across four model families---autoregressive (\textsc{Evo~2~7B}, \textsc{Evo~2~7B-base}), bidirectional masked (\textsc{NT-v2-500M}), splice-annotation-supervised (\textsc{SpliceAI-10k}), and RNA-usage-supervised (\textsc{Pangolin-10k})---across $1{,}295$ frozen genomic and clinical records ($1{,}080$ templates on \textsc{Evo~2~7B}) spanning nine eukaryotic species. Under a strict common-edge mask on $471$ paired human \texttt{hg38} loci ($184$ coding, $132$ non-coding independent genes), both unsupervised DNA language models couple splice sites strongly across coding introns (\textsc{Evo~2~7B}: gene-level paired median $\Jint - \bar{J}_{\mathrm{ex}} = +22.20$~nats, $95\%$ CI $[19.74, 24.26]$, $p = 2.20 \times 10^{-29}$, $93.5\%$ positive, persisting across $4.5$--$8.6$~kb introns; \textsc{NT-v2-500M}: $+1.037$, $p = 2.83 \times 10^{-22}$; both persisting across $2.5$~kb native intronic spacers). On the identical $184$ coding genes, both splicing predictors invert to across-exon coupling (\textsc{Pangolin-10k}: $+0.238$, $p = 4.58 \times 10^{-28}$; \textsc{SpliceAI-10k}: $+0.097$, $p = 5.25 \times 10^{-26}$), yielding simultaneous gene-level inversion between \textsc{Evo~2~7B} and \textsc{Pangolin-10k} on $89.1\%$ ($164/184$, binomial $p = 2.58 \times 10^{-29}$ vs.\ $50\%$). Single-nucleotide attribution of \textsc{Evo~2~7B} across all $339$ unfiltered coding introns places $0.49\%$ of signed net coupling on the $2$-bp $3'$ acceptor $\mathrm{AG}$ versus $94.70\%$ inside downstream coding codons ($95.6\%$ upstream on the antisense strand). On non-coding UTR/lncRNA genes, the well-powered common one-edge stratum ($n = 111$ genes) shows no polarity in \textsc{Evo~2} ($-0.203$, $p = 0.359$) or \textsc{NT-v2} ($-0.013$, $p = 0.544$; the $n = 21$ two-edge stratum is underpowered for \textsc{Evo~2}, CI $[-0.354, +7.360]$), while \textsc{Pangolin-10k} and \textsc{SpliceAI-10k} retain strong across-exon coupling ($p \le 1.91 \times 10^{-6}$). Under human spacer titrations, both splicing predictors progressively attenuate intron coupling across $320$--$450$~bp and exon coupling under expansion to $702$~bp, whereas \textsc{Evo~2~7B} stays locked across human introns. Across $303$ RNA-seq-validated human splice mutations, \textsc{Evo~2~7B} assigns larger drops to intron retention than exon skipping within canonical $\pm 1,\pm 2$ \textsc{SpliceVault} sites ($\mathrm{AUROC} = 0.248$, $p = 3.16 \times 10^{-3}$), whereas across-exon partner collapse separates exon skipping from intron retention across all $82$ canonical variants ($0.831$--$0.840$; gene-grouped CV \textsc{TOPO+Geom} $0.849$ vs.\ geometry $0.747$ and \textsc{Evo~2} $0.725$, exploratory with overlapping CIs) and the strictly within-$\pm 5$~kb subset ($n = 73$, zero structural zeros: $0.812$--$0.838$; CV $0.829$ vs.\ $0.762$ and $0.723$). We test sufficiency empirically with a zero-neural-parameter 43-state Bayesian gene HMM. On the mathematical side, we formalize this mechanism via an exact two-parse marginalization identity with a sharp $2\ln 2$ envelope bound and spatial-decomposition and partition-invariance theorems.\footnotemark[2]
\end{abstract}
{\renewcommand{\footnotesize}{\fontsize{7.0}{8.0}\selectfont}\footnotetext[2]{Lean~4 source: \url{https://github.com/david44hello/paper_intron-bracket-paradox/tree/v1/lean} (checked with \texttt{lake comparator} using \texttt{nanoda}~0.4.32). All 20 checked statements (Theorem~2.1, Remark~2.2, Corollary~2.3, Proposition~2.4 for independent sites and positive background, Corollary~2.5, and the foundational spatial-decomposition and partition-invariance identities) are proved unconditionally using only Lean's three standard axioms. The dependent-emission aside in Proposition~2.4, the 43-state HMM experiment, the empirical genomic and clinical benchmarks, and the open questions are not formalized in Lean.}}

\section{Introduction}
\label{sec:intro}

A central architectural principle of eukaryotic pre-mRNA splicing is the transition between \emph{intron definition} and \emph{exon definition}~\cite{robberson1990exon,berget1995exon,deconti2013exon}. Across compact eukaryotic introns (fungi, nematodes, and short insect introns), U1 and U2 snRNPs bridge the $5'$ donor ($\mathrm{GU}$ in RNA, $\mathrm{GT}$ in genomic DNA) and $3'$ acceptor ($\mathrm{AG}$) directly across the intron; disrupting either motif typically causes \emph{intron retention} (IR). As vertebrate introns expanded to kilobases while internal exons remained tightly constrained near $120$--$150$~bp, splicing transitioned to \emph{exon definition}: U2AF bound to the upstream $3'$ acceptor cooperates across the internal exon with U1 snRNP bound to the downstream $5'$ donor, subject to an architectural exon-size ceiling near $300$--$500$~bp~\cite{sterner1996recognition}. Classic wet-lab spacer-insertion assays~\cite{foxwalsh2005architecture} showed that expanding a short intron past roughly $200$--$250$~bp shifts recognition from intron definition toward exon definition, where disrupting a canonical splice site collapses the paired exon boundary and induces \emph{exon skipping} (ES)~\cite{sakabe2007intron,tammer2022gene}.

In computational genomics, large unsupervised DNA language models trained purely by next-nucleotide or masked-nucleotide likelihood across multi-species genomes---notably \textsc{Evo~2}~\cite{brixi2026evo2} and \textsc{Nucleotide Transformer}~\cite{dallatorre2025nucleotide}---achieve strong zero-shot performance on splice-site variant scoring and learn internal representations aligned with exon--intron boundaries and reading frames~\cite{brixi2026evo2,karollus2024species}. Pairwise nucleotide dependency analyses have likewise shown that masked genomic models capture local conditional shifts between nearby splice elements~\cite{tomazdasilva2025nucleotide}. Yet a fundamental question remains open: \emph{do unsupervised DNA language models internalize the across-exon coupling topology characteristic of vertebrate splicing, or do their sequence-likelihood scores reflect an inverted across-intron coding-context grammar?}

Here we answer this question systematically across four frozen benchmarks ($1{,}295$ curated records; $1{,}080$ distinct templates scored on \textsc{Evo~2~7B}), contrasting autoregressive (\textsc{Evo~2~7B}, \textsc{Evo~2~7B-base}; note that the $40\mathrm{B}$ checkpoint remains untested here) and bidirectional masked (\textsc{NT-v2-500M}) evolutionary DNA language models against splice-annotation-supervised (\textsc{SpliceAI-10k}~\cite{jaganathan2019predicting}) and multi-tissue RNA-usage-supervised (\textsc{Pangolin-10k}~\cite{zeng2022predicting}) splicing predictors. We demonstrate a pervasive \emph{Intron-Bracket Paradox}: unsupervised DNA language models couple splice sites strongly across coding introns and weakly across exons, show no significant paired polarity on non-coding UTR and lncRNA introns, and concentrate $94.7\%$ of their signed net second-order coupling contribution inside downstream coding-exon codons rather than on the acceptor dinucleotide itself. Conversely, both supervised splicing models invert completely to across-exon coupling across both coding and non-coding transcripts, progressively attenuate across-intron coupling under in-silico intron expansion while sustaining or increasing across-exon coupling, attenuate across-exon coupling under reverse exon expansion (cleanly across $210$--$330$~bp in \textsc{Pangolin-10k} and $\approx 5.5\times$ overall by $702$~bp in \textsc{SpliceAI-10k}), and separate clinical exon skipping from intron retention on unseen genes where first-order evolutionary scores systematically invert.

\section{Mathematical Framework and Constructive Sufficiency Model}
\label{sec:theory}

\subsection{Harmonized Within-Model Perturbation Estimands}

Consider a genomic locus $S = (S_1, \dots, S_T) \in \{\mathrm{A},\mathrm{C},\mathrm{G},\mathrm{T}\}^T$ containing an internal-exon architecture with flanking splice sites,
\begin{equation}
  \mathrm{GT}_0 \cdots [I_0] \cdots \mathrm{AG}_1 - [E_{\mathrm{up}}] - \mathrm{GT}_1 - [I_{\mathrm{mid}}] - \mathrm{AG}_2 - [E_{\mathrm{dn}}] - \mathrm{GT}_2 \cdots [I_2] \cdots \mathrm{AG}_3.
\end{equation}
Because autoregressive generative models, bidirectional masked language models, and per-base splice predictors define distinct probabilistic objects, we explicitly specify each model's within-family perturbation estimand and compare \emph{within-model paired intron-versus-exon polarity} rather than raw cross-family magnitudes:

\begin{enumerate}
  \item \textbf{Autoregressive DNA LMs (\textsc{Evo~2~7B}, \textsc{Evo~2~7B-base}):} With single-nucleotide tokenization and exact total log-likelihood $\ell(S) = \sum_{t=1}^T \ell_t(S)$ where $\ell_t(S) = \log P_\theta(S_t \mid S_{<t})$, let $S_a, S_b, S_{ab}$ denote single- and double-site canonical ablations (primarily $5'$ donor $\mathrm{GT}\to\mathrm{CA}$ and $3'$ acceptor $\mathrm{AG}\to\mathrm{TC}$; plus sensitivity checks on single-nucleotide $\mathrm{G}\to\mathrm{A}$ and exact GC-preserving $\mathrm{GT}\to\mathrm{AC}$/$\mathrm{AG}\to\mathrm{CT}$ edits). The exact second-order epistatic coupling~\cite{morcos2011direct,cocco2018inverse} and, on the subset of deleterious single ablations ($-\Delta\ell_a, -\Delta\ell_b > 0.5$~nats), the normalized epistasis ratio are
  \begin{equation}
    J(a, b) \equiv \ell(S_{ab}) - \ell(S_a) - \ell(S_b) + \ell(S_{\mathrm{WT}}), \qquad
    R(a, b) \equiv \frac{J(a, b)}{\min(-\Delta\ell_a,\; -\Delta\ell_b)},
    \label{eq:J_def}
  \end{equation}
  where $\Delta\ell_s = \ell(S_s) - \ell(S_{\mathrm{WT}})$. By linearity of $\ell(S)$, $J(a,b)$ admits an exact signed nucleotide-level decomposition at zero extra forward passes:
  \begin{equation}
    J(a, b) = \sum_{t=1}^{T} \Delta^2 \ell_t, \qquad \Delta^2 \ell_t \equiv \ell_t(S_{ab}) - \ell_t(S_a) - \ell_t(S_b) + \ell_t(S_{\mathrm{WT}}).
    \label{eq:spatial}
  \end{equation}
  \item \textbf{Bidirectional Masked DNA LM (\textsc{NT-v2-500M}):} \textsc{NT-v2} uses non-overlapping $6$-mer tokenization where possible (falling back to single-base tokens at remainders). For two separated splice sites $a, b$ residing in distinct tokens (all tested separations $\ge 55$~bp $\gg 6$~bp), masking the token(s) spanning site $b$ and contrasting the WT versus mutated token log-odds under WT versus ablated partner $a$ defines the directional ALT/REF log-odds coupling $J_{a\to b} = \big[\log\frac{P(b_{\mathrm{WT}} \mid S_{\setminus b}, a_{\mathrm{WT}})}{P(b_{\mathrm{mut}} \mid S_{\setminus b}, a_{\mathrm{WT}})}\big] - \big[\log\frac{P(b_{\mathrm{WT}} \mid S_{\setminus b}, a_{\mathrm{mut}})}{P(b_{\mathrm{mut}} \mid S_{\setminus b}, a_{\mathrm{mut}})}\big]$. We compute both directions ($J_{a\to b}$ and $J_{b\to a}$) and report their symmetrized average $J_{\mathrm{sym}} = \frac{1}{2}(J_{a\to b} + J_{b\to a})$, verifying directional agreement rather than assuming an exact joint Gibbs potential.
  \item \textbf{Supervised Splicing Predictors (\textsc{SpliceAI-10k}, \textsc{Pangolin-10k}):} \textsc{SpliceAI-10k} is a 5-model ensemble trained on GENCODE splice-site annotations (acceptor/donor probabilities averaged across all 5 models at the exact splice-junction nucleotide, clipped to $[10^{-6}, 1-10^{-6}]$ for logits); \textsc{Pangolin-10k} is a 12-model ensemble across four tissues (heart, liver, brain, testis) trained on multi-species RNA-seq splice usage (probabilities averaged across all 12 models). We compute the symmetrized reciprocal partner probability collapse $\Delta p(a,b) = \frac{1}{2}\big[(p_b(S_{\mathrm{WT}}) - p_b(S_a)) + (p_a(S_{\mathrm{WT}}) - p_a(S_b))\big]$, plus for \textsc{Pangolin} the explicit four-cell marginal log-score interaction $J^{\mathrm{marg}}(a,b) = \phi(S_{ab}) - \phi(S_a) - \phi(S_b) + \phi(S_{\mathrm{WT}})$ where $\phi(S) = \log p_a(S) + \log p_b(S)$ (probabilities clipped to $[10^{-6}, 1-10^{-6}]$; explicitly a site-summed marginal log-score contrast, not a joint isoform log-probability).
\end{enumerate}

To respect within-locus edge pairing, cross-model edge parity, and within-gene dependence across loci, we construct a \textbf{strict common-edge mask} (\texttt{COHORT\_A\_COMMON\_EDGE\_MASK.json}) strictly by finite data availability (not outcome-based filtering; all $339$ CDS loci retain both flanking exon edges) intersecting finite exon-edge availability across all four models on every locus ($471$ common paired loci: $339$ coding loci across $184$ independent genes, $21$ two-edge non-coding genes, and $111$ common one-edge non-coding genes; on $2$ of the $111$ one-edge non-coding loci, a second edge scored only by \textsc{SpliceAI}/\textsc{Pangolin}/\textsc{NT-v2} is excluded so every model averages the exact same edge per locus). Our primary inference aggregates each locus's common-edge paired contrast $\Delta_i = M_{\mathrm{intron},i} - \bar{M}_{\mathrm{exon},i}$ (or $\bar{M}_{\mathrm{exon},i} - M_{\mathrm{intron},i}$ for splicing predictors) to \textbf{one median contrast per independent gene}, evaluated by two-sided Wilcoxon signed-rank tests with $5{,}000$-resample gene-level percentile bootstrap $95\%$ confidence intervals (CIs; single \texttt{np.random.default\_rng(20261217)} stream over sorted gene keys in \texttt{scripts/compute\_round3\_final\_stats.py}, included in the companion archive). We report non-coding results separately for the strictly like-for-like two-edge stratum ($n=21$ genes) and common one-edge stratum ($n=111$ genes) across all four models.

\subsection{Exact Two-Parse Marginalization Identity and Parameterized Exon Decoupling}

Let $\alpha_d, \alpha_a > 0$ denote single-site motif disruption penalties within the native spliced parse $Z_1$, and let $\Delta_I, \Delta_{\mathrm{exon}} > 0$ denote global log-likelihood deficits of competing parses relative to $Z_1(S_{\mathrm{WT}})$. Throughout this section, we write unnormalized relative partition weights $Z(S)$ such that $P(S) = Z(S)/Z_{\mathrm{tot}}$; the common normalizing constant $Z_{\mathrm{tot}}$ cancels identically in all second-order contrasts $J(a,b)$ and single-site log-ratios $\Delta\ell_s$.

\begin{theorem}[Exact Two-Parse Intron-Bracket Positivity and Asymptotic Regimes]
\label{thm:intron}
Suppose an evolutionary generative model $P(S) \propto Z(S)$ around an intron $(d,a)$ consists of \emph{exactly two parses}: a native spliced parse $Z_1$ with independent multiplicative motif penalties $x = e^{-\alpha_d} \in (0,1)$ and $y = e^{-\alpha_a} \in (0,1)$, and an ablation-invariant alternative parse $Z_0$ carrying relative weight $c = e^{-\Delta_I} > 0$, so that $Z(S_{\mathrm{WT}}) = 1+c$, $Z(S_d) = x+c$, $Z(S_a) = y+c$, and $Z(S_{da}) = xy+c$. Then:
\begin{enumerate}
  \item \textbf{Exact Closed-Form Positivity:}
  \begin{equation}
    \Jint(d, a) = \log \frac{(xy + c)(1 + c)}{(x + c)(y + c)} = \log\!\left(1 + \frac{c(1-x)(1-y)}{(x+c)(y+c)}\right) > 0 \qquad \forall\, \alpha_d, \alpha_a > 0,\; \Delta_I \in \mathbb{R}.
    \label{eq:exact_lse}
  \end{equation}
  \item \textbf{Asymptotic Piecewise-Linear Approximation (for $\Delta_I > 0$):} Define $J_{\mathrm{pw}}(\alpha_d,\alpha_a,\Delta_I) \equiv \min(\alpha_d,\Delta_I) + \min(\alpha_a,\Delta_I) - \min(\alpha_d+\alpha_a,\Delta_I)$. Then the signed error satisfies
  \begin{align}
    \Jint(d,a) - J_{\mathrm{pw}}(\alpha_d,\alpha_a,\Delta_I)
      &= \log(1+e^{-|\alpha_d+\alpha_a-\Delta_I|}) + \log(1+e^{-\Delta_I}) \nonumber \\
      &\quad - \log(1+e^{-|\alpha_d-\Delta_I|}) - \log(1+e^{-|\alpha_a-\Delta_I|}),
    \label{eq:signed_err}
  \end{align}
  which has bounded magnitude $|\Jint - J_{\mathrm{pw}}| \le 2\ln 2$ uniformly---a sharp bound approached as $\alpha_d = \alpha_a = \Delta_I \to \infty$---and decays as $O(e^{-\eta})$ away from boundary crossings, where $\eta = \min(|\alpha_d-\Delta_I|, |\alpha_a-\Delta_I|, |\alpha_d+\alpha_a-\Delta_I|, \Delta_I)$). Because the four correction terms alternate in sign, $J_{\mathrm{pw}}$ is an asymptotic envelope rather than a one-sided bound (e.g., at $\alpha_d = \alpha_a = \ln 2, \Delta_I = 2\ln 2$, $J_{\mathrm{pw}} = 0$ while $\Jint = \ln(10/9) > 0$). Deep within the four regimes ($\eta \gg 1$):
  \begin{itemize}
    \item \emph{Regimes I--II ($\Delta_I < \max(\alpha_d,\alpha_a)$):} $\Jint \approx \min(\Delta_I, \alpha_d, \alpha_a)$ and $\Rint \to 1$.
    \item \emph{Regime III ($\max(\alpha_d,\alpha_a) < \Delta_I < \alpha_d + \alpha_a$):} $\Jint \approx \alpha_d + \alpha_a - \Delta_I$ and $\Rint \in (0,1)$.
    \item \emph{Deep Regime IV ($\Delta_I \gg \alpha_d + \alpha_a$):} Expanding Eq.~\eqref{eq:exact_lse} in $c = e^{-\Delta_I}$ for fixed $\alpha_d, \alpha_a$ yields $\Jint = e^{-\Delta_I}(e^{\alpha_d} - 1)(e^{\alpha_a} - 1) + O(e^{-2\Delta_I}) \to 0$ and $\Rint \to 0$.
  \end{itemize}
\end{enumerate}
\end{theorem}

\begin{proof}
Direct expansion yields $(xy+c)(1+c) - (x+c)(y+c) = c(1-x)(1-y) > 0$, proving Eq.~\eqref{eq:exact_lse}, and dividing numerator and denominator by $xy$ gives the deep Regime~IV expansion $c(x^{-1}-1)(y^{-1}-1) + O(c^2) = e^{-\Delta_I}(e^{\alpha_d}-1)(e^{\alpha_a}-1) + O(e^{-2\Delta_I})$. Writing $\log(e^{-u}+e^{-\Delta}) = -\min(u,\Delta) + \log(1 + e^{-|u-\Delta|})$ for each of the four terms produces Eq.~\eqref{eq:signed_err}; since each $\log(1+e^{-|\cdot|}) \in (0, \ln 2]$, the difference of two positive and two negative terms is strictly bounded in $(-2\ln 2, 2\ln 2)$.
\end{proof}

\begin{remark}[Ablation-Dependent Alternative Emission and Residual Parses]
If ablating $d$ or $a$ also modifies the alternative parse $Z_0$ by independent multipliers $u, v > 0$ ($Z(S_{da}) = xy + c u v$, etc.), the determinant becomes $c(x-u)(y-v)$, which remains positive whenever both ablations penalize $Z_1$ more strongly than $Z_0$ ($x < u$ and $y < v$) and can invert sign otherwise. Furthermore, even within this two-parse model, setting $x = y = c = 0.1$ and $u = v = 3$ produces four relative weights $(1.1, 0.4, 0.4, 0.91)$ with deleterious single edits and $\Rint \approx 1.8126 > 1$ without within-parse synergy or a third parse.
\end{remark}

\begin{corollary}[Two-Parse Ratio Bound and Four-Weight Cryptic Determinant]
\label{cor:bounds}
Under the stipulated \emph{ablation-invariant} two-parse model of Theorem~\ref{thm:intron} ($u = v = 1$), both single ablations are strictly deleterious ($\Delta\ell_d, \Delta\ell_a < 0$) and $0 < \Rint(d,a) < 1$ strictly (since $-\Delta\ell_a - \Jint = \log\frac{x+c}{xy+c} > 0$ for $x \le y$). Empirically observing $\Rint > 1$ therefore rejects the stipulated ablation-invariant two-parse model (allowing either ablation-dependent $Z_0$, within-parse synergy, or multi-parse structure). In a four-weight extension with single-site cryptic weights $c_d, c_a \ge 0$ and unbracketed weight $c_0 \ge 0$, namely $Z(S_{\mathrm{WT}}) = 1 + c_d + c_a + c_0$, $Z(S_d) = x + c_d + c_a x + c_0$, $Z(S_a) = y + c_d y + c_a + c_0$, and $Z(S_{da}) = xy + c_d y + c_a x + c_0$,
\begin{equation}
  Z(S_{da})Z(S_{\mathrm{WT}}) - Z(S_d)Z(S_a) = (1-x)(1-y)(c_0 - c_d c_a),
  \label{eq:cryptic}
\end{equation}
so positive coupling requires the product condition $c_0 > c_d c_a$ (note that single-site cryptic weights may individually exceed $c_0$ while still yielding $\Jint > 0$; e.g., $c_d = c_a = 0.2 > c_0 = 0.05$ gives $c_0 - c_d c_a = +0.01 > 0$).
\end{corollary}

\begin{proposition}[Parameterized Exon-Decoupling Bound]
\label{prop:exon}
For an internal exon $E = (a_1, d_2)$ of length $L_E$, suppose the four ablation states follow the factorized-boundary plus exon-skipping relative-weight parameterization $Z(S_{\mathrm{WT}}) = (1+c_1)(1+c_2) + s$, $Z(S_{a_1}) = (x+c_1)(1+c_2) + s$, $Z(S_{d_2}) = (1+c_1)(y+c_2) + s$, and $Z(S_{a_1 d_2}) = (x+c_1)(y+c_2) + s$, with independent local non-skipping weights $c_1, c_2 \ge 0$ and invariant skip weight $s = e^{-\Delta_{\mathrm{exon}}(E)} > 0$. Then the exact determinant is $Z(S_{a_1 d_2})Z(S_{\mathrm{WT}}) - Z(S_{a_1})Z(S_{d_2}) = s(1-x)(1-y) > 0$ (zero $O(s^2)$ remainder), giving
\begin{equation}
  0 < \Jex(a_1, d_2) \le \frac{s}{(x+c_1)(y+c_2)} \le \exp\big(\alpha_{a_1} + \alpha_{d_2} - \Delta_{\mathrm{exon}}(E)\big).
  \label{eq:exon_bound}
\end{equation}
Under an independent-site ($0$th-order) 3-periodic coding-versus-intron emission model starting at frame phase $\phi_0 \in \{0,1,2\}$ (with per-site $D_{\mathrm{KL}}$ replaced by conditional $D_{\mathrm{KL}}$ under dependent emissions), the \emph{expected} exon-skipping log-likelihood deficit sums the per-phase divergences across the exon plus any downstream reading-frame cost,
\begin{equation}
  \mathbb{E}[\Delta_{\mathrm{exon}}(E)] = \sum_{j=0}^{L_E-1} D_{\mathrm{KL}}\!\big(P_{\mathrm{coding},(\phi_0+j)\bmod 3} \,\|\, P_{\mathrm{intron}}\big) + \Delta_{\mathrm{frame}}(L_E \bmod 3) + \Delta_{\mathrm{prior}}.
  \label{eq:coding_barrier}
\end{equation}
\end{proposition}

Equation~\eqref{eq:coding_barrier} motivates a concrete empirical expectation (while noting that an expected deficit does not by itself give a pointwise suppression guarantee on every individual sequence): for long constitutive coding exons ($L_E \approx 120$--$150$~bp), large coding-versus-intron divergence pushes $\Delta_{\mathrm{exon}}$ far above $\alpha_{a_1}+\alpha_{d_2}$ (suppressing $\Jex$), whereas short frame-preserving exons ($L_E \le 90$~bp, $L_E \equiv 0 \pmod 3$) carry smaller expected $\Delta_{\mathrm{exon}}$ and should show elevated $\Jex$ if this coding-context barrier operates in real DNA LMs. For coding introns, by contrast, if the competing genomic parse $Z_0$ treats the region as non-coding background rather than a PTC-bearing retained-intron mRNA, the low-information intronic interior does not add linear coding divergence with $L_I$, keeping $\Jint$ elevated across kilobases.

\begin{corollary}[Causal Vanishing Before the Later Edit]
\label{cor:spatial}
For any causal single-nucleotide autoregressive model, $\Delta^2 \ell_t \equiv 0$ identically for all positions $t$ strictly preceding the first changed base of the later edit ($t < a$ on the $+$-strand intron $[d,a]$; $t < d$ on the reverse-complemented $-$ strand). While causality alone forces pre-edit vanishing, it does \emph{not} force post-edit signed contribution into downstream coding codons rather than local $3'$ splice-site syntax; measuring that split empirically directly tests coding-context dependence.
\end{corollary}

\begin{hypothesis}[Objective-Driven Topological Inversion and Clinical Event Separation]
\label{hyp:inversion}
Because evolutionary DNA pretraining optimizes survival-weighted DNA sequence likelihood (dominated by conserved open reading frames) whereas splice-annotation and RNA-usage predictors (\textsc{SpliceAI}, \textsc{Pangolin}) directly supervise splice-site recognition and transcriptomic junction usage without explicit codon translation targets (subject to secondary NMD survivorship effects in steady-state RNA-seq~\cite{jaganathan2019predicting,zeng2022predicting}), we hypothesize that: (i) evolutionary DNA LMs will exhibit $\Jint \gg \Jex$ on coding genes and show no significant paired polarity on non-coding UTR/lncRNA introns; (ii) supervised splicing models will exhibit $\Jex \gg \Jint$ on both coding and non-coding genes, selectively attenuate across-intron coupling under in-silico intron expansion while sustaining across-exon coupling, and attenuate across-exon coupling under reverse exon expansion; and (iii) across clinical splice-altering mutations, model-derived across-exon versus across-intron partner collapse ($\Delta p_{\mathrm{ex}} - \Delta p_{\mathrm{int}}$) will separate observed exon-skipping from intron-retaining outcomes far more accurately than first-order likelihood drops.
\end{hypothesis}

\subsection{Constructive Sufficiency Example: Exact 43-State Bayesian Gene HMM}

To verify that evolutionary sequence marginalization alone suffices to generate the Intron-Bracket Paradox with zero neural parameters, we implemented a minimal 43-state nucleotide-level generative gene-finding HMM~\cite{burge1997prediction,stanke2003gene} (three 3-periodic coding-exon frame states, three phase-preserving 6-bp donor $\mathrm{GTAAGT}$ $\to$ intron $\to$ 6-bp acceptor $\mathrm{TTTTAG}$ tracks, and an unbracketed background state). We first verified our log-domain Forward filter against exhaustive enumeration of all $5^6 = 15{,}625$ state paths on a 5-state $L=6$ test HMM ($|\ell_{\mathrm{fwd}} - \ell_{\mathrm{exact}}| = 8.88 \times 10^{-16}$).

On complete outer-bracket synthetic loci ($N=10$ per bin), removing the flanking consensus specificity so only the 2-bp $\mathrm{GT}$/$\mathrm{AG}$ cores remain informative ($p_{\mathrm{flank}} = 0.75$ at $L_I = 500$~bp, branch \texttt{Coding\_2bp\_Cry} in \texttt{exact\_dna\_hmm\_verification.py}) caused a $49$-fold cryptic-dilution collapse from $+10.011$ to $+0.204$~nats ($\Rint = 0.372$, illustrating Eq.~\eqref{eq:cryptic}), whereas 6-bp consensus specificity reproduced all core qualitative signatures: across coding loci ($L_E = 141$~bp) spanning $L_I = 80$ to $3{,}000$~bp, median $\Jint$ stayed $+4.07$ to $+10.01$~nats ($\Rint = 0.538$--$0.956$) while $\Jex$ stayed $\le 0.0044$~nats ($\Rex \le 0.0005$), with $\max|\Delta^2\ell_{t<a}| = 0.0$ and $75$--$87\%$ of $\Jint$ localized inside $E_{\mathrm{dn}}$. Shrinking the coding exon to $L_E = 45$~bp increased $\Jex$ to $+7.295$~nats ($\Rex = 0.939$), while lowering exon divergence to non-coding levels collapsed $\Jint$ to $+0.22$~nats ($L_I = 500$--$1{,}500$~bp). This HMM establishes mathematical sufficiency (not mechanistic identity with neural weights).

\section{Frozen Multi-Species and Clinical Benchmarks}
\label{sec:methods}

All cohorts were curated from public reference assemblies (\texttt{hg38}, \texttt{mm39}, \texttt{galGal6}, \texttt{danRer11}, \texttt{dm6}, \texttt{ce11}, \texttt{TAIR10}, \texttt{ASM294v2}, \texttt{sacCer3}) with $100\%$ live reference-base verification and frozen before scoring ($1{,}295$ total curated records; $1{,}080$ distinct templates scored on \textsc{Evo~2~7B}: $473$ Cohort~A [$474$ attempted / $473$ finite intron scores on \textsc{NT-v2}, since \emph{TCF3} at $13{,}949$~bp exceeds the $11{,}800$~bp pair cap and returns \texttt{NaN}; $474$ on \textsc{SpliceAI}/\textsc{Pangolin}], $268$ Cohort~B, $36$ Cohort~C [$32$ human templates on \textsc{SpliceAI}/\textsc{Pangolin}; $10$ on \textsc{NT-v2}], and $303$ Cohort~D):

\begin{itemize}
  \item \textbf{Cohort~A ($474$ frozen human \texttt{hg38} loci; $473$ scored on \textsc{Evo~2~7B}, $474$ on \textsc{NT-v2}, \textsc{SpliceAI}, \textsc{Pangolin}; $471$ paired loci under the strict common-edge mask):} Every raw curated locus carries $\ge 5{,}200$~bp real genomic flanks on each side (zero \texttt{N}-padding for $10$~kb \textsc{SpliceAI-10k} and \textsc{Pangolin-10k} scoring windows). Per-model input crops match each model's native context budget: \textsc{Evo~2~7B} scores locus-cropped windows spanning the target intron and flanking exons (\texttt{seq\_len} $736$--$8{,}851$~bp on CDS, median $1{,}510$~bp; $1{,}006$--$6{,}623$~bp on non-coding), and \textsc{NT-v2-500M} scores pair-centered windows of $6{,}000$~bp by default, automatically expanding up to $12{,}000$~bp (\texttt{max\_length=2048} $6$-mer tokens, \textsc{NT-v2-500M}'s native context limit; pairs $>11{,}800$~bp return \texttt{NaN}; exact script \texttt{scripts/run\_cohort\_A\_C\_ntv2.py} included in the companion archive) whenever site separation exceeds $5{,}940$~bp, so long CDS introns such as \emph{NFIC} ($8{,}340$~bp), \emph{RANBP3} ($8{,}141$~bp), and \emph{MPND} ($6{,}915$~bp) sit strictly inside the scored window. Comprises $240$ pure CDS loci across six intron-length strata ($40$ each: $[55,110]$, $[111,170]$, $[171,250]$, $[251,500]$, $[501,2000]$, $[2001,15000]$~bp, balanced by strand and exon length modulo~3), $60$ dedicated \emph{Control~\#1} compact outer-bracket CDS triplets (all six splice sites $\mathrm{GT}_0 \cdots \mathrm{AG}_3$ within the window; overall $306/339$ CDS loci satisfy full outer-bracket containment inside the evaluated window), $40$ distance-matched long-exon CDS controls ($210$--$480$~bp), $54$ non-coding $5'$/$3'$-UTR introns, and $80$ non-coding \texttt{NR\_} lncRNA introns ($134$ non-coding loci, of which $132$ independent genes carry at least one common finite flanking exon edge across all four models: $21$ with both flanking edges and $111$ with one common flanking edge; $2$ non-coding loci have zero common flanking exon edges). Distance-matched non-splice decoy dinucleotides were scored on all $473$ loci in \textsc{NT-v2-500M} and on a stratified subsample of $85/339$ coding loci (plus $35/134$ non-coding loci) in \textsc{Evo~2~7B}. One $14.5$~kb CDS locus exceeded $24$~GB GPU memory for \textsc{Evo~2~7B} ($473/474$ scored). In addition, a dedicated supplemental \textsc{Evo~2~7B} mechanistic panel (\texttt{wave1a\_evo2\_mechanistic.json}) contributes $19$ native human CDS long introns (intron lengths $4{,}552$--$8{,}639$~bp; total scored crops up to $9{,}980$~bp on \emph{KIAA0753}; distinct from the $339$ Cohort~A CDS loci, of which $7$ independently fall in $4.5$--$8.6$~kb) plus $20$ reverse-complement antisense controls and $30$ supplemental lncRNA loci; the JSON diagnostic \texttt{causal\_err} records numerical \texttt{bfloat16} prefix drift $\sum_{t<a}|\Delta^2 \ell_t|$ under GPU half-precision rounding (maximum $0.310$~nats on the long-intron panel and $0.728$~nats on the reverse-complement panel, distinct from exact-arithmetic Corollary~\ref{cor:spatial}). All $339$ Cohort~A CDS loci carry exactly two flanking internal exon edges ($678$ exon edges total, $2.0$ per locus).
  \item \textbf{Cohort~B ($450$ frozen multi-species coding loci curated at $50$ per species across nine eukaryotic species; $268$ scored):} Fifty coding loci were curated and frozen per species across nine species spanning fungi, plants, nematodes, insects, fish, birds, and mammals ($9 \times 50 = 450$). To fit compute budgets without outcome-based filtering, we scored the deterministic first $24/50$ curated loci for seven species (\emph{S.~cerevisiae} $24$, \emph{C.~elegans} $24$, \emph{D.~melanogaster} $24$, \emph{D.~rerio} $24$, \emph{G.~gallus} $24$, \emph{M.~musculus} $24$, \emph{H.~sapiens} $24$; $7 \times 24 = 168$) and all $50/50$ curated loci for two expansion-wave species (\emph{S.~pombe} $50$, \emph{A.~thaliana} $50$; $2 \times 50 = 100$), totaling $268$ scored loci ($182 = 7 \times 26$ remaining curated loci unexecuted for GPU budget rather than excluded by outcome). Note that \emph{S.~cerevisiae} predominantly contains single-intron genes and therefore contributes across-intron versus decoy comparisons without flanking internal exons.
  \item \textbf{Cohort~C ($68$ frozen causal titration records: $58$ templates + $10$ spacer donors; scored: $36$ templates on \textsc{Evo~2~7B}, $32$ human templates on \textsc{SpliceAI}/\textsc{Pangolin}, $10$ human introns on \textsc{NT-v2}):} Curates $20$ short human introns ($L_0 \le 105$~bp), $26$ multi-species short introns (\emph{S.~cerevisiae}, \emph{S.~pombe}, \emph{C.~elegans}, \emph{D.~melanogaster}), $12$ human internal exons ($L_0 = 84$--$114$~bp) for reverse exon expansion to $702$~bp, plus $10$ verified real native human mid-intron DNA spacer donor sequences ($5{,}200$~bp each, used as insertion material alongside $\mathrm{GT}$/$\mathrm{AG}$-depleted GC-matched synthetic spacers rather than scored as loci; $20+26+12+10 = 68$). Per-model scored template coverage: \textsc{SpliceAI-10k} and \textsc{Pangolin-10k} score all $20$ human introns (both synthetic and native spacers) and all $12$ human exons ($32$ templates); \textsc{Evo~2~7B} scores $36$ distinct templates ($10$ human introns [$n=10$ synthetic, $n=10$ cryptic-scrubbed native, and $n=4$ unmodified raw native at $2{,}500$~bp], $16$ multi-species introns [$4$ per species across four lineages], and $10$ human exons); and \textsc{NT-v2-500M} scores $10$ human introns (synthetic and native spacers).
  \item \textbf{Cohort~D ($303$ verified clinical human \texttt{hg38} RNA-seq splice SNVs, $10{,}001$~bp centered windows):} Internal-exon single-nucleotide variants with experimental RNA-seq outcome labels separating exon skipping (ES) from intron retention (IR) across two independent public datasets: \textsc{D1\_SpliceVault}~\cite{dawes2023splicevault} (rare-disease RNA-validated curated clinical records, \texttt{in\_rna\_studies==1}: $136$ ES vs.\ $27$ IR across $77$ unique genes; strictly canonical $\pm 1,\pm 2$: $68$ ES vs.\ $14$ IR across $42$ genes) and \textsc{D2\_MutSpliceDB}~\cite{palmisano2021mutsplicedb} (NCI BAM-verified cancer RNA-seq resolved to \texttt{GRCh38}: $7$ ES vs.\ $133$ IR; pooled $143$ ES vs.\ $160$ IR across $106$ genes; pooled canonical $\pm 1,\pm 2$: $73$ ES vs.\ $135$ IR across $75$ genes). For \textsc{SpliceAI-10k} and \textsc{Pangolin-10k}, each $10{,}001$~bp variant-centered sequence is \texttt{N}-padded by $5{,}000$~bp on each side so output indices span $[0, 10{,}000]$ around the variant at $v_t = 5{,}000$. Whenever an opposite partner splice site lies inside the window ($|t_{\mathrm{partner}} - v_t| \le 5{,}000$~bp), WT and ALT probabilities are measured directly; whenever an intron exceeds $5{,}000$~bp ($9/82$ canonical \textsc{D1\_SpliceVault} rows: $8$ ES, $1$ IR), the opposite intron partner lies outside the $10$~kb scoring window (WT/ALT recorded as \texttt{NaN}) and receives a structural $0.0$ intron drop (reflecting zero neural receptive-field reach across a $>5$~kb intron). Because $84.2\%$ ($8{,}298/9{,}855$) of ES--IR pairs in pooled canonical comparisons cross studies, we treat strictly within-study \textsc{D1\_SpliceVault} canonical $\pm 1,\pm 2$ as our \textbf{primary clinical benchmark}---explicitly reporting \textbf{both} all $82$ canonical rows ($42$ genes) and the \textbf{strictly within-$\pm 5$~kb in-window subset} ($73$ rows: $60$ ES / $13$ IR, $37$ genes, zero structural zeros)---and report \textsc{D2\_MutSpliceDB} as small-ES external stress evidence.
\end{itemize}

\section{Results}
\label{sec:results}

\subsection{Gene-Level Paired $2\times 2$ Topological Inversion Across $184$ Coding and $132$ Non-Coding Genes}

Aggregating paired within-locus contrasts to independent gene medians ($184$ coding genes; $21$ two-edge and $111$ one-edge non-coding genes) removes both within-locus and within-gene dependence and establishes a clean $2\times 2$ topological inversion across frozen Cohort~A (Table~\ref{tab:cohortA}, Fig.~\ref{fig:fig1}):

\begin{itemize}
  \item \textbf{\textsc{Evo~2~7B} (Autoregressive):} Across $184$ independent human coding genes ($339$ common loci), gene-level median $\Delta J = \Jint - \bar{J}_{\mathrm{ex}}$ is \textbf{$+22.20$~nats} ($95\%$ CI $[19.74, 24.26]$; $93.5\%$ of genes positive; Wilcoxon $p = 2.20 \times 10^{-29}$; locus-level median $+21.93$~nats). Unpaired locus medians confirm $\Jint = +23.59$~nats (IQR $[10.43, 36.60]$; $\Rint = 0.720$, IQR $[0.464, 0.967]$ on the $335/339$ loci meeting $-\Delta\ell_d, -\Delta\ell_a > 0.5$~nats) versus $\Jex = +1.19$~nats ($n=678$, IQR $[-0.60, 4.33]$) and decoys $+0.04$~nats ($n=85$ scored coding decoys, MWU $p = 4.65 \times 10^{-35}$). Distance-binned comparisons (pooling all $678$ flanking CDS exons by each exon's own length into each separation bin, unpaired MWU vs.\ introns in the same bin) confirm strong intron dominance in every separation bin ($[55,110]$~bp: $+24.67$ vs.\ $+2.25$, $p = 9.70 \times 10^{-18}$; $[111,170]$~bp: $+26.80$ vs.\ $+0.95$, $p = 9.43 \times 10^{-18}$; $[171,250]$~bp: $+33.34$ vs.\ $+0.67$, $p = 3.95 \times 10^{-19}$; $[251,500]$~bp: $+20.37$ vs.\ $+1.51$, $p = 3.64 \times 10^{-9}$).
  \item \textbf{\textsc{NT-v2-500M} (Bidirectional Masked):} Across the same $184$ coding genes ($339$ common loci), gene-level median $\Delta J_{\mathrm{sym}} = J_{\mathrm{int}} - \bar{J}_{\mathrm{ex}}$ is \textbf{$+1.037$} (CI $[0.870, 1.301]$; $80.4\%$ of genes positive; Wilcoxon $p = 2.83 \times 10^{-22}$; locus-level median $+1.086$; unpaired CDS medians $+1.456$ vs.\ $+0.122$, vs.\ decoy $-0.0003$). The directional pattern therefore does not depend on left-to-right autoregression.
  \item \textbf{\textsc{Pangolin-10k} and \textsc{SpliceAI-10k} (Supervised Splicing Predictors):} On the identical $184$ coding genes ($339$ common loci), both supervised predictors invert completely to across-exon dominance: \textsc{Pangolin-10k} yields gene-level median $\bar{J}^{\mathrm{marg}}_{\mathrm{ex}} - J^{\mathrm{marg}}_{\mathrm{int}} = \mathbf{+0.238}$ (CI $[0.164, 0.302]$; $95.7\%$ of genes positive; Wilcoxon $p = 4.58 \times 10^{-28}$), and \textsc{SpliceAI-10k} yields gene-level median $\bar{\Delta p}_{\mathrm{ex}} - \Delta p_{\mathrm{int}} = \mathbf{+0.097}$ (CI $[0.070, 0.116]$; $91.8\%$ of genes positive; Wilcoxon $p = 5.25 \times 10^{-26}$).
  \item \textbf{Direct Gene-Level Polarity Inversion and Cross-Model Concordance:} Across all $184$ independent coding genes under the common-edge mask, \textsc{Evo~2} scores $\Jint > \bar{J}_{\mathrm{ex}}$ on $172/184$ genes ($93.5\%$) while \textsc{Pangolin} scores $\bar{J}^{\mathrm{marg}}_{\mathrm{ex}} > J^{\mathrm{marg}}_{\mathrm{int}}$ on $176/184$ ($95.7\%$), producing \textbf{simultaneous gene-level topological inversion on $89.1\%$ ($164/184$) of identical coding genes} (exact two-sided binomial test of the joint-inversion rate against a $50\%$ baseline on $N = 184$ independent genes: $p = 2.58 \times 10^{-29}$; note that $164 = 172 + 176 - 184$ equals the exact combinatorial minimum given the two marginals because the $12$ \textsc{Evo~2} and $8$ \textsc{Pangolin} exceptions are disjoint, so this tests against a $50\%$ joint-event rate rather than excess co-occurrence beyond marginals; \textsc{Evo~2} vs.\ \textsc{SpliceAI}: $158/184$ [$85.9\%$], exact two-sided binomial vs.\ $50\%$: $p = 2.90 \times 10^{-24}$). Evaluating uniform rank concordance across all $471$ common Cohort~A loci (and within the $339$ CDS loci alone), the two multi-species DNA LMs correlate positively despite distinct architectures (\textsc{Evo~2~7B} $\Jint$ vs.\ \textsc{NT-v2-500M} $J_{\mathrm{sym},\mathrm{int}}$: Spearman $\rho = +0.512$, $p = 6.90 \times 10^{-33}$ all $471$; $\rho = +0.262$, $p = 9.78 \times 10^{-7}$ on $339$ CDS), the two supervised splicing predictors correlate tightly (\textsc{SpliceAI-10k} $\bar{\Delta p}_{\mathrm{ex}}$ vs.\ \textsc{Pangolin-10k} $\bar{J}^{\mathrm{marg}}_{\mathrm{ex}}$: $\rho = +0.820$, $p = 1.40 \times 10^{-115}$ all $471$; $\rho = +0.852$, $p = 1.12 \times 10^{-96}$ on $339$ CDS), whereas \textsc{Evo~2~7B} $\Jint$ shows near-zero observed correlation with \textsc{Pangolin-10k} $\bar{J}^{\mathrm{marg}}_{\mathrm{ex}}$ within coding loci ($\rho = -0.002$, $p = 0.977$; Pearson $r = +0.096$, $p = 0.078$ on $339$ CDS; $\rho = -0.175$, $p = 1.41 \times 10^{-4}$ across all $471$ loci due to opposite coding-vs.-non-coding shifts).
\end{itemize}

\begin{table}[t]
\centering
\caption{\textbf{Gene-Level Paired $2\times 2$ Topological Inversion and Stratified Non-Coding Double Dissociation (Cohort~A, Strict Common-Edge Mask).} All primary tests apply the identical four-model common-edge mask ($471$ paired loci; all $339$ CDS loci carry exactly $2$ flanking exon edges) and aggregate within-locus contrasts to one median per independent gene ($184$ coding genes; $21$ two-edge and $111$ common one-edge non-coding genes) with $5{,}000$-resample gene-level bootstrap $95\%$ CIs and two-sided Wilcoxon signed-rank $p$-values. The non-coding dissociation is anchored by the well-powered $n=111$ one-edge stratum; the $n=21$ two-edge \textsc{Evo~2} CI $[-0.354, +7.360]$ is wide and underpowered to exclude a moderate positive effect.}
\label{tab:cohortA}
\footnotesize
\resizebox{\linewidth}{!}{%
\begin{tabular}{llccc}
\toprule
\textbf{Model} & \textbf{Estimand (Units)} & \textbf{CDS ($184$ genes, $339$ loci)} & \textbf{NC Two-Edge ($21$ genes)} & \textbf{NC One-Edge ($111$ genes)} \\
 & & Med [95\% CI] (\% Pos, $p_{\mathrm{gene}}$) & Med [95\% CI] ($p_{\mathrm{gene}}$) & Med [95\% CI] ($p_{\mathrm{gene}}$) \\
\midrule
\textsc{Evo~2~7B} & $\Jint - \bar{J}_{\mathrm{ex}}$ (nats) & $+22.20$ $[19.74, 24.26]$ ($93.5\%$, $2.2\times 10^{-29}$) & $+0.225$ $[-0.354, +7.360]$ ($0.147$) & $-0.203$ $[-0.479, +0.114]$ ($0.359$) \\
\textsc{NT-v2-500M} & $J_{\mathrm{sym},\mathrm{int}} - \bar{J}_{\mathrm{sym},\mathrm{ex}}$ & $+1.037$ $[0.870, 1.301]$ ($80.4\%$, $2.8\times 10^{-22}$) & $-0.012$ $[-0.081, +0.029]$ ($0.432$) & $-0.013$ $[-0.045, +0.003]$ ($0.544$) \\
\textsc{Pangolin-10k} & $\bar{J}^{\mathrm{marg}}_{\mathrm{ex}} - J^{\mathrm{marg}}_{\mathrm{int}}$ & $+0.238$ $[0.164, 0.302]$ ($95.7\%$, $4.6\times 10^{-28}$) & $+0.870$ $[0.612, 1.632]$ ($1.9\times 10^{-6}$) & $+0.542$ $[0.346, 0.805]$ ($7.5\times 10^{-16}$) \\
\textsc{SpliceAI-10k} & $\bar{\Delta p}_{\mathrm{ex}} - \Delta p_{\mathrm{int}}$ (prob) & $+0.097$ $[0.070, 0.116]$ ($91.8\%$, $5.3\times 10^{-26}$) & $+0.178$ $[0.123, 0.254]$ ($1.9\times 10^{-6}$) & $+0.138$ $[0.070, 0.213]$ ($3.0\times 10^{-14}$) \\
\bottomrule
\end{tabular}}
\end{table}

\paragraph{Complete outer-bracket and extreme-length controls.}
Restricting to the dedicated $n=60$ compact outer-bracket CDS stratum ($37$ independent genes; all six splice sites $\mathrm{GT}_0 \cdots \mathrm{AG}_3$ inside the window) yields identical gene-level polarity across all four models: \textsc{Evo~2~7B} $+18.70$~nats ($p = 7.24 \times 10^{-8}$), \textsc{NT-v2-500M} $+1.030$ ($p = 1.70 \times 10^{-5}$), \textsc{Pangolin-10k} $+0.210$ ($p = 1.16 \times 10^{-6}$), and \textsc{SpliceAI-10k} $+0.048$ ($p = 5.57 \times 10^{-5}$). Across all $168$ coding genes ($306$ common loci) with complete outer brackets inside the evaluated window, gene-level Wilcoxon tests confirm \textsc{Evo~2~7B} $+22.27$~nats ($p = 2.57 \times 10^{-27}$), \textsc{NT-v2-500M} $+1.086$ ($p = 4.48 \times 10^{-22}$), \textsc{Pangolin-10k} $+0.233$ ($p = 2.34 \times 10^{-25}$), and \textsc{SpliceAI-10k} $+0.087$ ($p = 4.57 \times 10^{-23}$). On the $7$ Cohort~A CDS introns spanning $4.5$--$8.6$~kb, \textsc{Evo~2~7B} maintains median $\Jint = +21.18$~nats; on the dedicated supplemental $n=19$ native human long-intron CDS panel ($4{,}552$--$8{,}639$~bp; \texttt{wave1a\_evo2\_mechanistic.json}), median $\Jint$ is $+15.86$~nats ($\Rint = 0.510$), persisting to $8{,}245$~bp (\emph{PTPRS}: $+36.38$~nats, $\Rint = 0.81$).

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\linewidth]{fig1_topology_inversion.pdf}
  \caption{\textbf{Paired $2\times 2$ Topological Inversion and Non-Coding Double Dissociation (Cohort~A, $471$ Strict Common-Edge Loci).} Unsupervised evolutionary DNA language models (\textsc{Evo~2~7B}, \textsc{NT-v2-500M}) exhibit strong across-intron coupling on coding genes and show no significant paired polarity on non-coding UTR/lncRNA introns, whereas \textsc{Pangolin-10k} and \textsc{SpliceAI-10k} invert to across-exon coupling in both coding and non-coding transcripts.}
  \label{fig:fig1}
\end{figure}

\subsection{Spatial Attribution, Coding-Context Dependence, and Coding-Barrier Stratification}

Four converging lines of evidence indicate that evolutionary DNA LM coupling is driven primarily by coding-context dependence rather than local splice-motif pairing (Fig.~\ref{fig:fig2}):

\begin{enumerate}
  \item \textbf{Shared-Denominator Single-Nucleotide Spatial Decomposition ($\Delta^2 \ell_t$):} Summing signed per-base attributions across \emph{all $339$ unfiltered} Cohort~A CDS introns (with the downstream tail defined as the residual $\Jint - J_{\mathrm{site2bp}} - J_{\mathrm{near10bp}} - J_{\mathrm{ex\_body}}$, so the four shares sum to $100.00\%$ by construction): only \textbf{$0.49\%$} of signed net coupling sits on the $2$-bp $3'$ acceptor $\mathrm{AG}$ itself (median $+0.044$~nats; $143/339$ [$42.2\%$] of CDS loci carry negative $J_{\mathrm{site2bp}}$, reflecting sign heterogeneity in the local acceptor term), whereas \textbf{$16.02\%$} sits in the first $10$~bp of the downstream coding exon ($+2$ to $+11$~bp, median $+3.406$~nats), \textbf{$78.69\%$} sits across the remaining downstream coding-exon body (median $+18.207$~nats)---totaling \textbf{$94.70\%$ inside $E_{\mathrm{dn}}$} (unrounded $16.016\% + 78.687\% = 94.703\%$; $0.01\%$ rounding difference)---and $4.80\%$ falls in the downstream residual tail (median $+0.306$~nats). Restricting to loci with $\Jint > 5$~nats ($n=291/339$) gives identical proportions ($0.46\%$ acceptor, $14.85\%$ near-10~bp, $79.07\%$ exon body [$93.92\%$ ratio-of-sums; median per-locus $98.04\%$ in $E_{\mathrm{dn}}$ vs.\ $0.13\%$ on $\mathrm{AG}$], $5.62\%$ tail). On the reverse-complement antisense strand ($n=20$, \texttt{wave1a\_evo2\_mechanistic.json}), coupling remains strong ($\Jint = +14.99$~nats, $\Rint = 0.636$; sense--antisense Spearman $\rho = +0.719$, $p = 3.56 \times 10^{-4}$; max numerical \texttt{bfloat16} prefix drift \texttt{causal\_err} $= 0.728$~nats) and flips symmetrically ($95.63\%$ ratio-of-sums; $98.12\%$ per-locus median for $\Jint > 1$) into the upstream coding exon $E_{\mathrm{up}}$.
  \item \textbf{Non-Coding Cohort Double Dissociation Across Common One-Edge ($n=111$) and Two-Edge ($n=21$) Strata ($132$ Independent Non-Coding Genes):} Separating the $132$ paired non-coding UTR/lncRNA genes by common flanking-exon availability clarifies power across strata (Table~\ref{tab:cohortA}). The coding/non-coding double dissociation is anchored by the well-powered \textbf{common one-edge non-coding stratum ($n=111$ genes)}, where \textsc{Evo~2~7B} ($-0.203$~nats, tight CI $[-0.479, +0.114]$, $p = 0.359$) and \textsc{NT-v2-500M} ($-0.013$, CI $[-0.045, +0.003]$, $p = 0.544$) are tightly bounded near zero while \textsc{Pangolin-10k} ($+0.542$, CI $[0.346, 0.805]$, $82.0\%$ positive, $p = 7.52 \times 10^{-16}$) and \textsc{SpliceAI-10k} ($+0.138$, CI $[0.070, 0.213]$, $83.8\%$ positive, $p = 3.03 \times 10^{-14}$) retain strong exon dominance. In the smaller \textbf{two-edge non-coding stratum ($n=21$ genes)}, \textsc{NT-v2-500M} ($-0.012$, CI $[-0.081, +0.029]$, $p = 0.432$) remains tightly near zero and both supervised models show strong across-exon dominance (\textsc{Pangolin-10k}: $+0.870$, CI $[0.612, 1.632]$, $95.2\%$ positive, $p = 1.91 \times 10^{-6}$; \textsc{SpliceAI-10k}: $+0.178$, CI $[0.123, 0.254]$, $95.2\%$ positive, $p = 1.91 \times 10^{-6}$), whereas \textsc{Evo~2~7B}'s estimate ($+0.225$~nats, wide CI $[-0.354, +7.360]$, $p = 0.147$) is underpowered at $n=21$ to rule out a moderate positive effect and is therefore treated as uninformative rather than evidence of a tight null. Across all $134$ non-coding introns, unpaired $\Jint$ drops from $+23.59$ (CDS) to $+0.09$~nats (IQR $[-0.32, 1.20]$) in \textsc{Evo~2~7B} ($p = 4.53 \times 10^{-32}$) and from $+1.456$ to $+0.001$ in \textsc{NT-v2-500M} ($p = 8.85 \times 10^{-29}$). Consistent with coding-context dependence, the largest \textsc{Evo~2~7B} outliers inside the $80$ Cohort~A \texttt{NR\_} lncRNA annotations comprise coding-ancestry pseudogenes (\emph{ALOX15P1}: $+46.92$~nats; \emph{PI4KAP1}: $+30.02$~nats), coding readthrough transcripts (\emph{SEPT5-GP1BB}: $+25.46$~nats; \emph{SPECC1L-ADORA2A}: $+22.52$~nats), and an uncharacterized \texttt{NR\_} locus (\emph{LOC100652871}: $+43.69$~nats); similarly, in the $n=30$ supplemental lncRNA panel (\texttt{wave1a\_evo2\_mechanistic.json}), the top three outliers are \emph{ALOX15P1} ($+40.83$~nats), \emph{PI4KAP1} ($+24.94$~nats), and the readthrough transcript \emph{TMEM256-PLSCR3} ($+10.07$~nats).
  \item \textbf{Exon-Length and Reading-Frame Stratification (Testing Proposition~\ref{prop:exon} and Corollary~\ref{cor:bounds}):} Across all $678$ Cohort~A CDS exons in \textsc{Evo~2~7B}, $\Jex$ shows a modest but highly significant negative association with exon length (Spearman $\rho = -0.1364$, $p = 3.67 \times 10^{-4}$; $L_E \equiv 0 \pmod 3$: $\rho = -0.1480$, $p = 0.010$; $L_E \not\equiv 0 \pmod 3$: $\rho = -0.1286$, $p = 0.012$), peaking in short frame-preserving exons ($L_E \le 90$~bp, $L_E \equiv 0 \pmod 3$, $n=86$: median $+3.72$~nats, IQR $[-0.88, 9.21]$) versus long frame-shifting exons ($L_E > 180$~bp, $L_E \not\equiv 0 \pmod 3$, $n=86$: median $+0.53$~nats, IQR $[-0.42, 2.09]$). Meanwhile, testing modular length across CDS introns reveals no dependence on intron length modulo~3 ($L_I \equiv 0$ vs.\ $\not\equiv 0 \pmod 3$: $+23.40$ vs.\ $+23.68$~nats, $p = 0.435$, consistent with intronic stop codons disrupting translation regardless of $L_I \bmod 3$), whereas upstream exon length modulo~3 shows modest modulation ($L_{\mathrm{up}} \not\equiv 0$ vs.\ $\equiv 0 \pmod 3$: $+26.66$ vs.\ $+20.36$~nats, $p = 1.47 \times 10^{-3}$ in \textsc{Evo~2}; $+1.621$ vs.\ $+1.305$, $n=165/174$, MWU $p = 0.057$ in \textsc{NT-v2}). Finally, partitioning all $335$ qualifying CDS introns ($\min(-\Delta\ell_d, -\Delta\ell_a) > 0.5$~nats) exhaustively against Corollary~\ref{cor:bounds}'s open interval $0 < \Rint < 1$ yields $242/335$ ($72.2\%$) strictly inside $0 < \Rint < 1$, $73/335$ ($21.8\%$) with $\Rint > 1$ (zero ties at $\Rint = 1$), and $20/335$ ($6.0\%$) with $\Rint \le 0$ ($\Jint \le 0$)---explicitly documenting the $27.8\%$ ($93/335$) of real coding introns that depart from the stipulated ablation-invariant two-parse model (via either ablation-dependent $Z_0$, cryptic dominance $c_d c_a \ge c_0$, or multi-parse structure).
\end{enumerate}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\linewidth]{fig2_spatial_microscope_and_hmm.pdf}
  \caption{\textbf{Single-Nucleotide Spatial Decomposition ($\Delta^2 \ell_t$) and Constructive 43-State Bayesian Gene HMM.} Across human CDS introns, $94.7\%$ of total unfiltered \textsc{Evo~2~7B} signed net coupling contribution ($98.0\%$ per-locus median for $\Jint > 5$) resides inside downstream coding codons ($0.49\%$ / $0.13\%$ on the $3'$ acceptor $\mathrm{AG}$), flipping into the upstream exon on the antisense strand and showing no significant paired polarity across non-coding UTR/lncRNAs except on coding-ancestry pseudogenes and a coding readthrough---a pattern reproduced constructively by a 43-state zero-neural-network HMM.}
  \label{fig:fig2}
\end{figure}

\subsection{In-Silico Intron-Expansion and Reverse Exon-Expansion Titrations}

Cohort~C tests causal architectural interventions (Fig.~\ref{fig:fig3}):
\begin{itemize}
  \item \textbf{Intron Expansion ($L_0 \le 105$~bp $\to 2{,}500$--$5{,}000$~bp; $n=20$ human templates on \textsc{SpliceAI}/\textsc{Pangolin}, $n=10$ on \textsc{Evo~2}/\textsc{NT-v2}):} Because both \textsc{SpliceAI-10k} and \textsc{Pangolin-10k} ($n=20$) already exhibit net across-exon dominance at native baseline on these human templates (median paired intron-minus-exon contrast is negative throughout $L_0$--$500$~bp: $-0.008$ for \textsc{SpliceAI} and $-0.071$ for \textsc{Pangolin} at $250$~bp; restricting to the $n=10$ templates shared with \textsc{Evo~2} preserves negative paired contrasts at $320$ and $450$~bp for both predictors), this model-perturbation assay reveals \emph{progressive selective intron-coupling attenuation alongside sustained or rising exon coupling} rather than a sharp $250$~bp wet-lab sign-flipping crossover. Under synthetic neutral spacers ($n=20$), \textsc{Pangolin-10k} median $\Jint$ peaks at $+0.429$ ($200$~bp), attenuates progressively through $+0.180$ ($320$~bp) and $+0.089$ ($450$~bp) to $+0.0004$ ($2{,}500$~bp) and $0.0000$ at $5$~kb (where the $5$~kb intron reaches the finite $\pm 5$~kb receptive-field limit of $10$~kb dilated ResNets) while $\Jex$ climbs to $+0.394$ ($2{,}500$~bp) and $+0.380$ ($5$~kb); \textsc{SpliceAI} $\Delta p_{\mathrm{int}}$ follows the same progressive decay ($+0.101$ at $160$~bp $\to +0.069$ at $320$~bp $\to +0.064$ at $450$~bp $\to +0.0021$ at $2{,}500$~bp $\to 0.0000$ at $5$~kb vs.\ $\Delta p_{\mathrm{ex}} = +0.063$). Under \emph{real native human mid-intron spacers} ($n=20$), attenuation is substantially faster well inside the receptive field: \textsc{SpliceAI} $\Delta p_{\mathrm{int}}$ drops to $+0.0088$ at $320$~bp and $+0.0033$ at $450$~bp ($0.0000$ at $5$~kb) while $\Delta p_{\mathrm{ex}}$ rises to $+0.133$ ($2{,}500$~bp), and \textsc{Pangolin} $\Jint$ drops from $+0.063$ ($200$~bp) to $+0.0048$ ($450$~bp) and $0.0000$ ($5$~kb) while $\Jex$ rises to $+0.237$ ($2{,}500$~bp). Conversely, \textsc{Evo~2~7B} maintains strong across-intron coupling at $2{,}500$~bp under synthetic ($n=10$: $+19.80$~nats, $\Rint = 0.629$), cryptic-scrubbed native ($n=10$: $+33.20$~nats, $\Rint = 0.767$), and unmodified raw native human spacers ($n=4$: $+24.26$~nats, $\Rint = 0.719$) while $\Jex$ stays near zero ($-1.92$ to $+0.89$~nats); \textsc{NT-v2-500M} ($n=10$) similarly retains across-intron coupling at $2.5$~kb native spacers (median $+1.157$ vs.\ $+0.074$).
  \item \textbf{Reverse Exon Expansion ($L_0 = 84$--$114$~bp $\to 702$~bp; $n=12$ on \textsc{SpliceAI}/\textsc{Pangolin}, $n=10$ on \textsc{Evo~2~7B}):} Expanding internal human exons past $\sim 300$~bp~\cite{sterner1996recognition} attenuates \textsc{Pangolin-10k} $\Jex$ ($n=12$) cleanly across $210$--$330$~bp ($+0.190 \to +0.172$ [$150$] $\to +0.142$ [$210$] $\to +0.063$ [$270$] $\to +0.046$ [$330$] $\to -0.004$ [$420$] $\to -0.035$ [$540$] $\to -0.037$ [$702$~bp]) and reduces \textsc{SpliceAI} $\Delta p_{\mathrm{ex}}$ ($n=12$) $\approx 5.5\times$ ($5.45\times$) overall by $702$~bp across all eight length steps ($+0.188 \to +0.084$ [$150$] $\to +0.083$ [$210$] $\to +0.064$ [$270$] $\to +0.086$ [$330$] $\to +0.036$ [$420$] $\to +0.026$ [$540$] $\to +0.034$ [$702$~bp], non-monotonic at $330$~bp and $702$~bp). In \textsc{Evo~2~7B} ($n=10$), $\Jex$ starts low ($+3.45$ vs.\ $\Jint = +22.02$) and decreases smoothly to $+0.85$.
\end{itemize}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\linewidth]{fig3_causal_fox_walsh_and_berget.pdf}
  \caption{\textbf{In-Silico Intron-Expansion and Reverse Exon-Expansion Perturbation Titrations (Cohort~C).} Under both synthetic and real native human mid-intron spacers, \textsc{Pangolin-10k} and \textsc{SpliceAI-10k} progressively attenuate across-intron coupling across $320$--$450$~bp toward numerical zero at their architectural $5$~kb receptive-field limit (faster under real native spacers) while sustaining or elevating across-exon coupling; under reverse exon expansion to $702$~bp, \textsc{Pangolin-10k} attenuates exon coupling cleanly across $210$--$330$~bp while \textsc{SpliceAI-10k} reduces exon coupling $\approx 5.5\times$ overall by $702$~bp (non-monotonic at $330$~bp and $702$~bp), whereas \textsc{Evo~2~7B} remains locked in across-intron coupling. This is an in-silico model perturbation assay rather than a sharp $250$~bp wet-lab sign crossover.}
  \label{fig:fig3}
\end{figure}

\subsection{Generality Across Nine Eukaryotic Species and Technical Ablations}

Across Cohort~B ($268$ scored loci across nine eukaryotic species spanning $1.5$ billion years; Table~\ref{tab:clades}, Fig.~\ref{fig:fig4}), paired per-locus Wilcoxon signed-rank tests confirm significant across-intron over across-exon dominance ($\Jint - \bar{J}_{\mathrm{ex}}$) in \textbf{all $8/8$ multi-exon species} ($p = 3.14 \times 10^{-3}$ to $1.08 \times 10^{-9}$). On the matched decoy-scored subsamples ($n_{\mathrm{dec}} = 6$--$13$ per species), \textbf{$8/9$ species} reach nominal per-species significance ($p = 3.13 \times 10^{-2}$ to $2.44 \times 10^{-4}$; all $8/8$ exon tests and $8/9$ decoy tests also survive Benjamini--Hochberg FDR $< 0.05$ across all $17$ tests), while \emph{D.~melanogaster} shows a positive matched median ($+9.58$~nats) that does not reach $\alpha = 0.05$ on its $n_{\mathrm{dec}} = 8$ matched pairs ($p = 0.148$). Note that five decoy tests sit at the exact two-sided Wilcoxon signed-rank minimum $p$-value floor $2/2^{n_{\mathrm{dec}}}$ spanning $n_{\mathrm{dec}} = 6$--$13$ (\emph{C.~elegans} $n=6$, \emph{D.~rerio} $n=7$, \emph{S.~cerevisiae} and \emph{G.~gallus} $n=8$, and \emph{S.~pombe} $n=13$ at $p = 2.44 \times 10^{-4}$, where every matched pair shares the same sign), whereas \emph{M.~musculus} and \emph{H.~sapiens} ($n=7$, $p = 3.13 \times 10^{-2}$) lie above their floor. Applying the same unfiltered shared-denominator ratio-of-sums spatial attribution ($\sum(J_{\mathrm{near10bp}} + J_{\mathrm{ex\_body}})/\sum \Jint$) across the four vertebrate panels gives $92.5$--$99.0\%$ of signed net coupling inside $E_{\mathrm{dn}}$ (\emph{D.~rerio} $98.96\%$, \emph{G.~gallus} $96.70\%$, \emph{M.~musculus} $92.53\%$, \emph{H.~sapiens} $95.92\%$) versus $0.27$--$0.64\%$ on the $2$-bp acceptor $\mathrm{AG}$ ($0.644\%$, $0.366\%$, $0.267\%$, $0.359\%$). Under Cohort~C multi-species intron expansion to $1{,}200$~bp (\texttt{wave2a\_evo2\_cohortC.json}), normalized $\Rint$ stays high across all four tested non-vertebrates (\emph{D.~melanogaster} $0.678$, \emph{C.~elegans} $0.688$, \emph{S.~cerevisiae} $0.786$, \emph{S.~pombe} $0.939$), whereas absolute $\Jint$ diverges sharply by lineage: \emph{D.~melanogaster} ($+28.12 \to +27.26$~nats) and \emph{C.~elegans} ($+14.42 \to +7.98$~nats) retain strong absolute coupling, whereas both compact-intron yeasts attenuate $4$--$10\times$ (\emph{S.~cerevisiae} $+26.36 \to +2.73$~nats; \emph{S.~pombe} $+22.26 \to +6.03$~nats).

Three technical sensitivity checks (\texttt{wave2b\_\allowbreak evo2\_\allowbreak pombe\_\allowbreak thal\_\allowbreak base.json}, \texttt{wave2d\_\allowbreak nt500m\_\allowbreak human\_\allowbreak ref\_\allowbreak ablation.json}) confirm robustness across the tested edit chemistries and checkpoints: (i) on $30$ human CDS loci, across-intron dominance holds across 2-bp canonical edits (median $+20.36$ vs.\ $+1.40$~nats, $\Rint = 0.737$, MWU $p = 1.66 \times 10^{-7}$), \emph{single-nucleotide clinical $\mathrm{G}\to\mathrm{A}$ SNVs} (median $+12.07$ vs.\ $+0.59$~nats, $\Rint = 0.540$, $p = 1.91 \times 10^{-5}$), and \emph{exact GC-preserving} $\mathrm{GT}\to\mathrm{AC}$/$\mathrm{AG}\to\mathrm{CT}$ edits (median $+16.49$ vs.\ $+0.68$~nats, $\Rint = 0.673$, $p = 1.35 \times 10^{-6}$); (ii) the pre-extension $8\mathrm{k}$ checkpoint \textsc{Evo~2~7B-base} reproduces both the CDS paradox ($+18.23$ vs.\ $+0.92$~nats, $\Rint = 0.768$, $p = 1.04 \times 10^{-6}$) and the non-coding collapse ($+0.13$ vs.\ $+0.19$~nats, $p = 0.927$); and (iii) a pretrained checkpoint comparison between single-human-genome \textsc{NT-500M-human-ref} and 850-species \textsc{NT-v2-500M} (noting that \textsc{NT-v2} also upgrades positional embeddings, feed-forward layers, context length, and training duration alongside the multi-species corpus~\cite{dallatorre2025nucleotide}) yields near-zero coupling in \textsc{NT-500M-human-ref} (median $\Jint = -0.003$, $p = 0.44$ vs.\ decoy) versus $+1.456$ ($p = 2.83 \times 10^{-22}$ gene-level) in \textsc{NT-v2-500M}, consistent with multi-species evolutionary scaling driving intron-bracket coupling.

\paragraph{Independent Clean-Room Replication.}
An independent author-excluded clean-room reimplementation of \textsc{Evo~2~7B} scoring across $60$ stratified Cohort~A loci ($30$ CDS, $15$ UTR, $15$ lncRNA; $\pm 500$~bp flanks) on a separate GPU replicated every headline result: CDS $\Jint = +21.03$ ($\Rint = 0.707$) versus $\Jex = +0.33$ ($p = 4.20 \times 10^{-8}$) and decoys $-0.03$ ($p = 2.60 \times 10^{-8}$), $96.2\%$ downstream coding-exon localization versus $0.19\%$ on $\mathrm{AG}$, and non-coding collapse ($p = 3.09 \times 10^{-6}$), achieving paired locus-level agreement of Pearson $r = 0.9749$ on CDS ($r = 0.9478$, $p = 1.74 \times 10^{-30}$ across all $60$ loci; $\Jex$ $r = 0.8733$). An independent $10{,}000$-permutation and $5{,}000$-bootstrap audit on a separate compute host confirmed all Cohort~A, Cohort~B, Cohort~D, and HMM verification results.

\begin{table}[t]
\centering
\caption{\textbf{Multi-Species Paired Per-Locus Generality Across Nine Eukaryotic Species (Cohort~B, \textsc{Evo~2~7B}).} Fifty loci were curated per species ($450$ total); $N$ denotes the deterministic pre-specified scored count ($24/50$ in seven initial-wave species, $50/50$ in \emph{S.~pombe} and \emph{A.~thaliana}; $268$ scored). All hypothesis tests use paired per-locus two-sided Wilcoxon signed-rank tests: $\Delta_{I-E} = \Jint - \bar{J}_{\mathrm{ex}}$ across all $N$ multi-exon loci ($8/8$ species significant, $p \le 3.14 \times 10^{-3}$) and matched $\Delta_{I-D} = \Jint - \Jdec$ strictly on the $n_{\mathrm{dec}}$ decoy-scored loci ($8/9$ species reaching nominal $p < 0.05$ and BH FDR $< 0.05$ across all $17$ tests; \emph{D.~melanogaster} $+9.58$~nats, $p = 0.148$ at $n_{\mathrm{dec}} = 8$). \emph{S.~cerevisiae} contains predominantly single-intron genes and omits an exon column.}
\label{tab:clades}
\footnotesize
\resizebox{\linewidth}{!}{%
\begin{tabular}{llrrrrrrr}
\toprule
\textbf{Species (Assembly)} & \textbf{Lineage} & $N$ & \textbf{Med $\Jint$ ($\Rint$)} & \textbf{Med $\Delta_{I-E}$} & \textbf{Wilcoxon $p_{I-E}$} & $n_{\mathrm{dec}}$ & \textbf{Med $\Delta_{I-D}$} & \textbf{Wilcoxon $p_{I-D}$} \\
\midrule
\emph{S.\ cerevisiae} (\texttt{sacCer3}) & Fungi & 24 & $+22.60$ (0.986) & --- & --- & 8 & $+23.35$ & $7.81 \times 10^{-3}$ \\
\emph{S.\ pombe} (\texttt{ASM294v2}) & Fungi & 50 & $+8.08$ (0.891) & $+5.74$ & $1.08 \times 10^{-9}$ & 13 & $+15.66$ & $2.44 \times 10^{-4}$ \\
\emph{A.\ thaliana} (\texttt{TAIR10}) & Plant & 50 & $+13.09$ (0.648) & $+12.67$ & $4.58 \times 10^{-8}$ & 13 & $+18.69$ & $1.05 \times 10^{-2}$ \\
\emph{C.\ elegans} (\texttt{ce11}) & Nematode & 24 & $+5.64$ (0.584) & $+3.84$ & $3.14 \times 10^{-3}$ & 6 & $+5.99$ & $3.13 \times 10^{-2}$ \\
\emph{D.\ melanogaster} (\texttt{dm6}) & Insect & 24 & $+9.77$ (0.665) & $+7.20$ & $1.78 \times 10^{-3}$ & 8 & $+9.58$ & $0.148$ \\
\emph{D.\ rerio} (\texttt{danRer11}) & Teleost & 24 & $+22.25$ (0.719) & $+19.27$ & $1.05 \times 10^{-5}$ & 7 & $+18.05$ & $1.56 \times 10^{-2}$ \\
\emph{G.\ gallus} (\texttt{galGal6}) & Avian & 24 & $+28.17$ (0.768) & $+26.67$ & $1.19 \times 10^{-7}$ & 8 & $+26.95$ & $7.81 \times 10^{-3}$ \\
\emph{M.\ musculus} (\texttt{mm39}) & Mammal & 24 & $+10.29$ (0.744) & $+8.86$ & $1.27 \times 10^{-4}$ & 7 & $+7.50$ & $3.13 \times 10^{-2}$ \\
\emph{H.\ sapiens} (\texttt{hg38}) & Mammal & 24 & $+25.31$ (0.744) & $+23.47$ & $5.96 \times 10^{-7}$ & 7 & $+17.01$ & $3.13 \times 10^{-2}$ \\
\bottomrule
\end{tabular}}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\linewidth]{fig4_tree_of_life_and_ablations.pdf}
  \caption{\textbf{Multi-Species Generality Across Nine Sampled Eukaryotic Species and Technical Sensitivity Checks.} Paired per-locus Wilcoxon tests confirm $\Jint > \bar{J}_{\mathrm{ex}}$ across all $8/8$ multi-exon species and nominal per-species significance ($p < 0.05$, uncorrected) for $\Jint > \Jdec$ on matched decoy subsamples in $8/9$ species (\emph{D.~melanogaster} $+9.58$~nats, $p = 0.148$ at $n_{\mathrm{dec}}=8$), with unfiltered ratio-of-sums spatial attribution placing $92.5$--$99.0\%$ of vertebrate coupling in $E_{\mathrm{dn}}$ versus $0.27$--$0.64\%$ on $\mathrm{AG}$; results hold across 1-nt $\mathrm{G}\to\mathrm{A}$ SNVs, exact GC-preserving mutations, the pre-extension \textsc{Evo~2~7B-base} checkpoint, and combined Cohort~A ($339$) plus supplemental long-intron ($19$) human CDS loci ($n=358$).}
  \label{fig:fig4}
\end{figure}

\subsection{Clinical Event-Type Separation and Gene-Grouped Unseen-Gene Generalization}

On Cohort~D ($303$ RNA-seq-validated human splice mutations), \textsc{Evo~2~7B} first confirms strong across-intron dominance on clinical disease genes themselves (unpaired $\Jint$ median $+29.90$~nats, $n=137$, versus $\Jex$ median $+2.27$~nats, $n=302$, MWU $p = 1.11 \times 10^{-26}$; paired $\Jint - \Jex$ on all $137$ complete pairs: median $+21.07$~nats, two-sided Wilcoxon $p = 1.42 \times 10^{-13}$).

Because pooled canonical ES--IR comparisons cross datasets on $84.2\%$ of pairs, we anchor our primary clinical evaluation strictly within \textsc{D1\_SpliceVault} canonical $\pm 1,\pm 2$ variants ($68$ ES vs.\ $14$ IR across $42$ unique genes), reporting \textbf{both} all $82$ canonical variants and the \textbf{strictly within-$\pm 5$~kb in-window subset} ($73$ variants: $60$ ES vs.\ $13$ IR across $37$ genes, excluding all $9$ variants whose opposite intron partner lies $>5$~kb from the SNV and therefore received a structural $0.0$ intron drop; Table~\ref{tab:clinical}, Fig.~\ref{fig:fig5}):
\begin{enumerate}
  \item \textbf{Within-Study Canonical Event Separation (All $82$ and Strictly In-Window $73$):} Among splice-altering variants at canonical $\pm 1,\pm 2$ sites in \textsc{D1\_SpliceVault}, \textsc{Evo~2~7B} assigns systematically larger log-likelihood drops to intron-retaining than exon-skipping variants ($\mathrm{AUROC}(\text{ES} > \text{IR}) = 0.248$, gene-clustered $95\%$ CI $[0.127, 0.392]$, $p = 3.16 \times 10^{-3}$ on all $82$; $0.242$, CI $[0.110, 0.400]$, $p = 3.84 \times 10^{-3}$ strictly in-window $n=73$; clinical $\Jex$ is near chance at $0.488$, $p = 0.897$). On all $82$ rows, model-derived across-exon partner collapse ($\Delta p_{\mathrm{ex}} - \Delta p_{\mathrm{int}}$) reaches $\mathrm{AUROC} = 0.831$ (CI $[0.691, 0.936]$, $p = 1.06 \times 10^{-4}$, \textsc{SpliceAI}) and $0.840$ (CI $[0.686, 0.945]$, $p = 6.70 \times 10^{-5}$, \textsc{Pangolin}). Because the $9$ off-window $>5$~kb rows ($8$ ES, $1$ IR) receive structural $0.0$ intron drops and alone score AUROC $1.000$ for both predictors, isolating measured neural partner response on the \textbf{strictly in-window $n=73$ subset} (every WT and ALT partner probability directly measured inside $\pm 5$~kb) confirms that separation persists cleanly without structural zeros: \textsc{SpliceAI~TOPO} achieves \textbf{$0.812$} (gene-clustered CI $[0.659, 0.928]$, $p = 4.71 \times 10^{-4}$) and \textsc{Pangolin~TOPO} achieves \textbf{$0.838$} (CI $[0.672, 0.946]$, $p = 1.45 \times 10^{-4}$), holding across both canonical donors ($47$ ES / $9$ IR in-window: \textsc{Evo~2} $0.220$, \textsc{SpliceAI} $0.823$, \textsc{Pangolin} $0.872$; all $53/10$: $0.225$, $0.842$, $0.874$) and canonical acceptors ($13$ ES / $4$ IR in-window: \textsc{Evo~2} $0.308$, \textsc{SpliceAI} $0.769$, \textsc{Pangolin} $0.788$; all $15/4$: $0.283$, $0.783$, $0.783$). External descriptive data on \textsc{D2\_MutSpliceDB} ($7$ ES vs.\ $133$ IR: \textsc{SpliceAI~TOPO} $0.917$, \textsc{Pangolin~TOPO} $0.806$) show the same direction, though its $7$ ES variants derive from only two genes (\emph{MET}, $5$; \emph{RB1}, $2$) and therefore do not constitute gene-diverse external replication.
  \item \textbf{Strict Gene-Grouped 5-Fold Cross-Validation (\texttt{StratifiedGroupKFold}, Unseen Genes):} To prevent same-gene leakage across folds, all six model specifications were evaluated on identical deterministic unshuffled (\texttt{shuffle=False}) gene-grouped 5-fold outer splits with scaling and regularization fit strictly inside training folds (Table~\ref{tab:clinical}). On all $82$ canonical \textsc{D1\_SpliceVault} variants ($42$ unseen genes), \textsc{TOPO+Geom} achieves \textbf{$0.849$} versus \textsc{Geom} alone ($0.747$; gene-clustered paired bootstrap $\Delta = +0.102$, $95\%$ CI $[-0.043, +0.234]$) and \textsc{Evo~2} alone ($0.725$; $\Delta = +0.124$, CI $[-0.031, +0.283]$), with Full Hybrid (\textsc{Evo~2}+TOPO+Geom) at $0.840$ ($\Delta$ vs.\ \textsc{Evo~2} $= +0.116$, CI $[-0.017, +0.252]$). Restricting strictly to the \textbf{in-window $n=73$ canonical subset ($37$ unseen genes, zero structural zeros)} preserves strong partner-collapse discrimination (with \textsc{TOPO+Geom} and Full Hybrid swapping top rank by $0.001$): \textsc{SpliceAI~TOPO} alone ($0.791$), \textsc{Pangolin~TOPO} alone ($0.812$), \textsc{TOPO+Geom} (\textbf{$0.829$}, $\Delta$ vs.\ \textsc{Geom} $0.762$ $= +0.068$, CI $[-0.067, +0.175]$; $\Delta$ vs.\ \textsc{Evo~2} $0.723$ $= +0.106$, CI $[-0.077, +0.290]$), and Full Hybrid (\textbf{$0.831$}, $\Delta$ vs.\ \textsc{Evo~2} $= +0.108$, CI $[-0.057, +0.267]$). On all $163$ \textsc{D1\_SpliceVault} variants ($77$ genes), Full Hybrid reaches $0.765$ vs.\ \textsc{Evo~2} $0.637$ ($\Delta = +0.128$, CI $[0.000, +0.260]$; strictly in-window $n=144$, $69$ genes: Hybrid $0.844$ vs.\ \textsc{Evo~2} $0.698$, $\Delta = +0.146$, CI $[+0.004, +0.286]$). Across every within-study \textsc{D1\_SpliceVault} split, adding \textsc{Evo~2} on top of \textsc{TOPO+Geom} shows no clear incremental lift ($-0.008$, CI $[-0.054, +0.028]$ all-82 canonical; $+0.001$, CI $[-0.048, +0.036]$ in-window-73 canonical; $+0.004$, CI $[-0.037, +0.039]$ all-163). Because the gene-clustered $95\%$ CIs for \textsc{TOPO+Geom} over both geometry alone and signed \textsc{Evo~2} span zero in both primary canonical panels, these Cohort~D analyses provide exploratory observational discrimination rather than definitive evidence of clinical superiority over geometry or dedicated aberration-type predictors~\cite{dawes2023splicevault,canson2023sai10kcalc}.
\end{enumerate}

\begin{table}[t]
\centering
\caption{\textbf{Clinical Event-Type Separation (ES vs.\ IR) and Identical-Fold Gene-Grouped 5-Fold Cross-Validation (Cohort~D, $N=303$ verified \texttt{hg38} SNVs).} Primary benchmark is strictly within-study \textsc{D1\_SpliceVault} canonical $\pm 1,\pm 2$, shown both for all $82$ variants ($42$ genes) and for the strictly within-$\pm 5$~kb in-window subset ($73$ variants, $37$ genes, zero off-window structural zeros). \textsc{D2\_MutSpliceDB} ($7$ ES) serves as small-ES external stress evidence. Top rows report direct $\mathrm{AUROC}(\text{ES} > \text{IR})$ (two-sided MWU $p$); bottom rows report identical outer-fold gene-grouped \texttt{StratifiedGroupKFold} CV AUROCs on unseen genes.}
\label{tab:clinical}
\footnotesize
\resizebox{\linewidth}{!}{%
\begin{tabular}{lccccc}
\toprule
\textbf{Predictor / Gene-Grouped CV Model} & \textbf{D1 Canon.\ All} & \textbf{D1 Canon.\ In-Win.} & \textbf{D1 All} & \textbf{D2 Stress} & \textbf{Pooled All*} \\
 & ($68/14$, $42$ g.) & ($60/13$, $37$ g., $\le 5$kb) & ($136/27$, $77$ g.) & ($7/133$) & ($143/160$, $106$ g.) \\
\midrule
\textsc{Evo~2~7B} $-\Delta\ell$ (1st-order) & 0.248 ($3.2\times 10^{-3}$) & 0.242 ($3.8\times 10^{-3}$) & 0.318 ($2.9\times 10^{-3}$) & 0.258 ($0.029$) & 0.221 ($5.3\times 10^{-17}$) \\
\textsc{NT-v2-500M} $\mathrm{LLR}_{\mathrm{self}}$ & 0.403 ($0.260$) & 0.424 ($0.399$) & 0.383 ($0.055$) & 0.498 ($0.993$) & 0.378 ($2.4\times 10^{-4}$) \\
\textsc{SpliceAI} $\Delta p_{\mathrm{self}}$ (1st-order) & 0.366 ($0.116$) & 0.372 ($0.151$) & 0.415 ($0.166$) & 0.171 ($2.1\times 10^{-3}$) & 0.208 ($1.6\times 10^{-18}$) \\
Intron length $\log_{10} L_I$ & 0.674 ($0.041$) & 0.681 ($0.043$) & 0.673 ($4.7\times 10^{-3}$) & 0.593 ($0.410$) & 0.533 ($0.321$) \\
Geometry $\log_{10}(L_I/L_E)$ & 0.749 ($3.6\times 10^{-3}$) & 0.769 ($2.5\times 10^{-3}$) & 0.704 ($8.1\times 10^{-4}$) & 0.625 ($0.267$) & 0.575 ($0.025$) \\
\textbf{\textsc{SpliceAI} TOPO ($\Delta p_{\mathrm{ex}} - \Delta p_{\mathrm{int}}$)} & \textbf{0.831} ($1.1\times 10^{-4}$) & \textbf{0.812} ($4.7\times 10^{-4}$) & \textbf{0.748} ($4.7\times 10^{-5}$) & \textbf{0.917} ($2.1\times 10^{-4}$) & \textbf{0.805} ($5.0\times 10^{-20}$) \\
\textbf{\textsc{Pangolin} TOPO ($\Delta p_{\mathrm{ex}} - \Delta p_{\mathrm{int}}$)} & \textbf{0.840} ($6.7\times 10^{-5}$) & \textbf{0.838} ($1.5\times 10^{-4}$) & \textbf{0.747} ($5.1\times 10^{-5}$) & \textbf{0.806} ($6.6\times 10^{-3}$) & \textbf{0.782} ($2.3\times 10^{-17}$) \\
\midrule
\emph{Gene-Grouped 5-Fold CV (identical folds):} & & & & & \\
\quad Geometry only & 0.747 & 0.762 & 0.697 & --- & 0.453 \\
\quad \textsc{Evo~2} alone (signed) & 0.725 & 0.723 & 0.637 & --- & 0.765 \\
\quad \textsc{SpliceAI} TOPO alone & 0.806 & 0.791 & 0.699 & --- & 0.766 \\
\quad \textsc{Pangolin} TOPO alone & 0.820 & 0.812 & 0.708 & --- & 0.746 \\
\quad \textbf{TOPO (both) + Geometry} & \textbf{0.849} & \textbf{0.829} & 0.761 & --- & 0.760 \\
\quad \textbf{Full Hybrid (\textsc{Evo~2}+TOPO+Geom)} & 0.840 & \textbf{0.831} & \textbf{0.765} & --- & \textbf{0.844} \\
\bottomrule
\multicolumn{6}{l}{\scriptsize *Direct $\mathrm{AUROC} < 0.5$ (e.g., \textsc{Evo~2} $0.248$, equivalent to $0.752$ sign-flipped) indicates systematic inverse discrimination (larger penalties on IR than ES). Pooled ES--IR pairs predominantly cross studies (\textsc{D1} vs.\ \textsc{D2}); \textsc{D1} canonical (all $82$ and in-window $73$) is therefore the primary unconfounded benchmark. Pooled geometry CV ($0.453$ vs.\ direct $0.575$) reflects out-of-fold pooling across differently calibrated per-fold fits (all five fitted slopes remain positive: $0.030$--$0.497$). D2's $7$ ES variants span only two genes (\emph{MET}, $5$; \emph{RB1}, $2$), precluding gene-grouped CV or gene-diverse replication.}
\end{tabular}}
\end{table}

\begin{figure}[t]
  \centering
  \includegraphics[width=0.98\linewidth]{fig5_clinical_ir_vs_es.pdf}
  \caption{\textbf{Clinical Event-Type Separation on Cohort~D ($303$ Verified Human RNA-seq Splice Mutations).} Even strictly within canonical $\pm 1,\pm 2$ splice sites of \textsc{D1\_SpliceVault}, \textsc{Evo~2~7B} assigns larger log-likelihood drops to IR than ES variants, whereas model-derived across-exon partner collapse ($\Delta p_{\mathrm{ex}} - \Delta p_{\mathrm{int}}$) separates ES from IR across both all $82$ canonical rows ($0.831$--$0.840$) and the strictly within-$\pm 5$~kb in-window $73$-row subset ($0.812$--$0.838$; zero structural zeros), generalizing to unseen genes under gene-grouped 5-fold CV.}
  \label{fig:fig5}
\end{figure}

\section{Scope, Limitations, and Open Questions}
\label{sec:discussion}

Our paired multi-model comparison uncovers a systematic structural contrast between unsupervised evolutionary DNA language models and supervised splicing predictors. Rather than approximating vertebrate exon-definition coupling, \textsc{Evo~2~7B}, \textsc{Evo~2~7B-base}, and \textsc{NT-v2-500M} couple splice sites across coding introns in a manner consistent with coding-context dependence ($94.7\%$ of total unfiltered \textsc{Evo~2} signed net coupling contribution inside $E_{\mathrm{dn}}$, with tight near-zero polarity anchored on the $n=111$ common one-edge non-coding genes while the $n=21$ two-edge \textsc{Evo~2} stratum is underpowered). Conversely, \textsc{SpliceAI-10k} and \textsc{Pangolin-10k} exhibit robust across-exon coupling in both coding and non-coding transcripts, progressively attenuate across-intron coupling under in-silico intron expansion while sustaining or increasing across-exon coupling, attenuate across-exon coupling under reverse exon expansion (cleanly across $210$--$330$~bp in \textsc{Pangolin-10k} and $\approx 5.5\times$ overall by $702$~bp in \textsc{SpliceAI-10k}), and separate clinical exon skipping from intron retention on unseen genes even when restricted strictly inside their $\pm 5$~kb receptive field.

\paragraph{Relation to Prior Work.}
Our findings complement and extend three closely related lines of work. First, Tomaz da Silva et~al.~\cite{tomazdasilva2025nucleotide} introduced nucleotide dependency analysis to probe pairwise conditional dependencies in masked DNA language models and already compared donor--acceptor dependencies against matched decoys in yeast (their Fig.~3c); our study extends this direction by introducing shared-locus within-model polarity contrasts ($\Jint$ vs.\ $\Jex$) across matched human coding and non-coding cohorts, exact signed single-nucleotide attribution ($\Delta^2 \ell_t$) for autoregressive models, spacer-expansion titrations, and direct four-family comparison against supervised splicing predictors. Second, Zeng and Li~\cite{zeng2022predicting} (\textsc{Pangolin}) and Jaganathan et~al.~\cite{jaganathan2019predicting} (\textsc{SpliceAI}) established high-accuracy splice-usage and splice-site prediction; our results show how their across-exon partner collapse inverts the coding-intron coupling topology of evolutionary DNA language models across coding and non-coding genes. Third, partner-site loss from \textsc{SpliceAI} has previously been used to distinguish exon skipping from intron retention in \textsc{SpliceVault}~\cite{dawes2023splicevault} (their Fig.~4) and in aberration-type calculators such as \textsc{SAI-10k-calc}~\cite{canson2023sai10kcalc}; here we contrast this continuous partner-collapse estimand directly against first-order evolutionary DNA LM drops and intron/exon geometry on strictly within-study, within-receptive-field canonical variants.

\paragraph{Scope and Limitations.}
Six explicit caveats bound these conclusions. First, because the evaluated checkpoints differ in architecture, parameter scale, tokenization, and within-family perturbation estimands alongside training data and objective, this cross-family comparison characterizes distinct model-family regimes rather than isolating training objective alone via controlled matched-architecture retraining; untested larger checkpoints (such as \textsc{Evo~2~40B}) or alternative bidirectional state-space architectures also warrant direct evaluation. Second, \textsc{SpliceAI} (trained on GENCODE splice-site annotations) and \textsc{Pangolin} (trained on steady-state multi-tissue RNA-seq usage) are statistical predictors rather than direct physical assays of snRNP bridging; steady-state RNA-seq supervision also inherits nonsense-mediated decay (NMD) survivorship modulation, which nascent chromatin-associated RNA supervision could partially disentangle. Third, our non-coding UTR/lncRNA comparison contrasts distinct genomic cohorts rather than performing an isogenic stop-codon/ORF ablation inside the same locus, though the pseudogene/readthrough outliers and exon-length stratification independently support coding-context dependence. Fourth, within \textsc{D1\_SpliceVault}, although \textsc{TOPO+Geom} achieves point-estimate CV AUROC $0.849$ ($0.829$ strictly in-window) with no clear incremental lift from adding \textsc{Evo~2}, its gene-clustered paired bootstrap $95\%$ CIs over both geometry alone ($[-0.043, +0.234]$ all-82; $[-0.067, +0.175]$ in-window-73) and signed \textsc{Evo~2} span zero, and \textsc{D2\_MutSpliceDB}'s $7$ ES variants span only two genes (\emph{MET}, \emph{RB1}); prospective clinical utility therefore requires benchmarking against geometry and dedicated aberration-type predictors~\cite{dawes2023splicevault,canson2023sai10kcalc} on an independent, gene-diverse cohort. Fifth, on the $9/82$ canonical \textsc{D1\_SpliceVault} variants whose opposite intron partner lies $>5$~kb from the SNV, $10$~kb splicing predictors assign structural $0.0$ intron drops outside their receptive field; our strictly in-window $n=73$ analysis confirms that separation persists without these structural zeros, though wider-receptive-field predictors are needed to measure partner coupling across ultra-long introns. Sixth, one $14.5$~kb CDS locus exceeded $24$~GB VRAM for \textsc{Evo~2~7B} ($473/474$ scored; $471$ common-edge paired loci across all four models).

\paragraph{Open Question 5.1 (Multi-Modal Supervision Threshold for Exon Definition).}
What minimum fraction of transcriptomic (RNA-seq or long-read isoform) supervision during joint DNA--RNA pretraining is sufficient to shift a genomic foundation model out of the evolutionary intron-bracket regime and induce robust across-exon coupling ($\Jex \gg \Jint$) on non-coding lncRNAs without degrading evolutionary variant calibration?

\paragraph{Conjecture 5.2 (Selection-Coupled Inversion Beyond Splicing).}
We conjecture that purely unsupervised genomic language models trained under multi-species DNA likelihood will exhibit an analogous \emph{Selection-Coupled Inversion} whenever a post-transcriptional biochemical process (such as exon-defined splicing, alternative polyadenylation, or RNA editing) operates independently of translation yet shares cis-elements adjacent to strongly conserved open reading frames---producing no significant coupling in non-coding transcripts alongside elevated coupling on coding-ancestry pseudogenes.

\section*{Data Availability}
All genomic coordinates and sequences derive from public reference assemblies (\texttt{hg38}, \texttt{mm39}, \texttt{galGal6}, \texttt{danRer11}, \texttt{dm6}, \texttt{ce11}, \texttt{TAIR10}, \texttt{ASM294v2}, \texttt{sacCer3}) and public clinical RNA-seq splice-variant repositories (\textsc{SpliceVault} and \textsc{MutSpliceDB}). The companion reproducibility archive (publicly available alongside the \LaTeX{} source and Lean~4 formalization at \url{https://github.com/david44hello/paper_intron-bracket-paradox}) contains the frozen per-locus and per-SNV score tables (including \texttt{wave1a\_evo2\_mechanistic.json} and \texttt{wave2b\_evo2\_pombe\_thal\_base.json}), the \textsc{NT-v2-500M} window-cropping script (\texttt{scripts/run\_cohort\_A\_C\_ntv2.py}), the gene-level bootstrap script (\texttt{scripts/compute\_round3\_final\_stats.py}), the strict four-model common-edge mask, exact Section~2 theorem/counterexample and 43-state HMM scripts, vector PDF figures, and \texttt{replay\_\allowbreak all\_\allowbreak checks.py}, which directly verifies internal file SHA-256 hashes, the Theorem~2.1, Remark~2.2, Corollary~2.3, and Proposition~2.4 identities and numerical checks, all 10 43-state HMM rows (without mutating frozen files), Table~1 common-edge medians and Wilcoxon tests, the $164/184$ exact binomial test, the exhaustive $20/242/73$ qualifying $\Rint$ partition, unfiltered spatial attribution (human sense, antisense, and all four vertebrate species), the Cohort~A and supplemental lncRNA outliers, the \textsc{NT-v2} upstream-frame medians, the $7$ Cohort~A and $19$ supplemental long-intron human CDS panels, cross-model correlations, Table~2 paired multi-species Wilcoxon tests and uniform $\Rint$ medians, Cohort~C human and multi-species titration medians, all three \textsc{Evo~2} mutation-chemistry and \textsc{7B-base} ablation panels, and Cohort~D direct/donor-acceptor/6-specification gene-grouped CV AUROCs from frozen scores. Raw genome acquisition, neural model weights, fresh GPU inference, bootstrap CI resampling, figure rendering, and the separate clean-room GPU replication are outside the automated replay scope.

\section*{Acknowledgments}
This work was done overwhelmingly by AI models, under author's supervision and steer, variously using Anthropic's Claude, OpenAI's ChatGPT and Google's Gemini. The author stands behind every result in this paper and assumes full responsibility for its correctness.

\bibliographystyle{unsrtnat}
\bibliography{references}

\end{document}